\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=21mm,bottom=19mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,xcolor,fancyhdr,booktabs,enumitem,tikz,needspace,caption,titlesec,hyperref}
\setlist[enumerate]{leftmargin=1.85em,itemsep=2pt,topsep=4pt,parsep=0pt}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\definecolor{ink}{HTML}{16384F}
\definecolor{teal}{HTML}{006058}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdftitle={Lattice addition for smooth four-polytopes with the same normal fan},pdfauthor={Ziyang Zhou}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\lin}{\operatorname{lin}}
\newcommand{\st}[1]{\par\Needspace{4\baselineskip}\medskip\noindent\textbf{\color{ink}#1.}\enspace}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{teal}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 2pt}{4pt}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Lattice addition for smooth four-polytopes\\[4pt] with the same normal fan\par}
\medskip
{\large Ziyang Zhou\par}
\smallskip
{\small Jimei University, Xiamen, Fujian, China\par}
{\small \href{mailto:hfllty0712@gmail.com}{\texttt{hfllty0712@gmail.com}} (corresponding author)\par}
\smallskip
{\small\sffamily\color{teal} 22 December 2026}
\end{center}

\begin{abstract}
Let $P$ and $Q$ be full-dimensional lattice polytopes of dimension four with the same smooth normal fan. We prove that every lattice point of $P+Q$ is the sum of a lattice point of $P$ and a lattice point of $Q$. In particular, every smooth four-dimensional lattice polytope has the integer decomposition property. The proof separates a dimension-independent lattice-covering criterion for convex averages of independently translated basis boxes from the local geometry needed to place these boxes. The local argument combines integral sections, a unified missing-corner classification, a several-height transfer criterion, a two-layer group criterion, and an exact capacity test at collapsed stops. In dimension four the incidences of unit triangular faces and unit tetrahedral facets reduce the construction to four types of matched vertices.
\end{abstract}

\section{The result and the proof strategy}\label{intro}
Let $M$ be a lattice, $M_{\R}=M\otimes_{\Z}\R$, and $P_M=P\cap M$. A full-dimensional lattice polytope in $M_{\R}$ is \emph{smooth} if the primitive edge steps at each vertex form a basis of $M$ (more generally, for any lattice polytope, a basis of its direction lattice). We use outer normal fans. We address the common-fan case of Oda's question \cite{Oda}. In the language of toric varieties this is the surjectivity of multiplication for two ample line bundles on a smooth projective toric fourfold. The version allowing a strictly coarser fan on the second summand lies outside the statement.

Fakhruddin~\cite{Fak} proved the ample--nef case in dimension two; Haase, Nill, Paffenholz and Santos~\cite{HNPS} established the stronger planar lattice-point addition result without the smoothness assumption. In dimension three, Ogata~\cite{Ogata} obtained normal generation under an adjoint-bundle hypothesis, and Xin~\cite{Xin} obtained finiteness results for multiplication maps on a fixed smooth projective toric threefold. The integer decomposition property for individual smooth three-polytopes was established by Micha{\l}ek and AI tools~\cite{Mic} and by Curtis and Liu~\cite{CL}. The author's previous work~\cite{Zhou} established the common-fan case in dimension three. In higher dimension, Haase and Hofmann~\cite{HH} gave a mixed decomposition theorem with a relative edge-length condition. Crespo, Pelayo and Santos~\cite{CPS} discuss further connections between Oda's question and lattice-point problems in toric geometry. The theorem below treats dimension four without additional length or depth hypotheses.

\begin{thm}\label{main}
Let $M$ be a lattice of rank four. If $P,Q$ are full-dimensional lattice polytopes in $M_{\R}$ with the same smooth normal fan, then
\[
  (P+Q)\cap M=(P\cap M)+(Q\cap M).
\]
\end{thm}

\begin{cor}\label{idp}
Every smooth four-dimensional lattice polytope has the integer decomposition property, meaning $(mP)_M=P_M+\cdots+P_M$ with $m$ terms for each $m\ge1$. More generally, lattice addition holds for any nonempty finite family with the same smooth normal fan in dimension four.
\end{cor}
\begin{proof}
Restricting to the affine lattice of the polytope reduces to rank four. Partial sums share the same normal fan, so applying Theorem~\ref{main} inductively (with identical summands for the first assertion) yields the result.
\end{proof}

\st{Why local boxes matter} Fix $z\in(P+Q)_M$. A decomposition is a lattice point of $P\cap(z-Q)$. A useful way to find one is to choose a different lattice basis at each vertex. The averaging argument of \cite{Zhou} lets us combine these choices even when the bases are unrelated. The extra freedom used here is to translate the two copies of each box independently.

At an ordinary smooth corner the first candidate is the unit cube generated by the four primitive edge steps. A unit triangle at the vertex already prevents this cube from fitting. In four dimensions two such triangles can meet at a single vertex, or share an edge in a unit tetrahedron. We organize the proof by these incidences. All edge lengths below are lattice lengths. A \emph{unit $r$-simplex} is a smooth $r$-simplex of edge length one.

\st{Organization of the proof} Section~\ref{tools} establishes the global box criterion in arbitrary rank. Section~\ref{geometry} develops the basic local geometry---descending simplices, section lifting, simplex transfers, integral turning, two-level bundles, and a unified missing-corner theorem---and deduces lattice addition in dimensions at most three. Section~\ref{reduce} excludes narrow configurations and establishes the incidence and target-depth reductions. Section~\ref{criteria} isolates the exact transfer criteria used in the constructions; in particular, the equality case in the two-layer criterion requires reachability on the terminal facet, not merely an inequality of capacities.

It remains to treat four types of matched vertices: no incident marked triangle (Appendix~\ref{off}); a marked tetrahedron (Sections~\ref{tetra} and~\ref{triple}); two complementary marked triangles (Section~\ref{meeting}); and one marked triangle outside a marked tetrahedron (Sections~\ref{rule}--\ref{zero}). Section~\ref{end} assembles the four cases and summarizes all local box placements in Table~\ref{tab:boxes}. Appendix~\ref{proj} proves the narrow-projection reductions. Neither appendix uses Theorem~\ref{main}.

\st{Formal verification} Theorem~\ref{main} and Corollary~\ref{idp} have been verified in Lean~4. The source code is available at \href{https://github.com/LearnChtholly/oda-smooth-4d-lean}{github.com/LearnChtholly/oda-smooth-4d-lean}.

\section{The global lattice-covering criterion}\label{tools}
\subsection{Incident slack coordinates}
A \emph{primitive facet slack} is the affine function $s=h-\langle n,\cdot\rangle$, where $n$ is the primitive outer normal of the facet and $h$ is its support value. It vanishes on the facet and is nonnegative inside. For corresponding facets on $P$ and $Q$ the linear parts coincide and the support constants add on $P+Q$. We write $H_s$ for the slack of $s$ on $P+Q$ evaluated at $z$; in particular $H_i$ abbreviates $H_{y_i}$ for a side coordinate $y_i$. In single-side formulas we write $L$ for either $P$ or $Q$: support constants such as $a_L$ may differ between $P$ and $Q$, whereas linear coefficients describing the fan are common.

We record two basic consequences of smoothness and common normal fans used throughout:
\begin{enumerate}
\item \emph{Smooth vertex step property.} At a smooth vertex $v$ of $L$, the incident primitive slacks form lattice coordinates on $M$. The primitive step along an edge leaving $v$ increases exactly one incident slack by $1$ and leaves the remaining incident slacks at $0$; we say it \emph{releases} that slack. In particular, every primitive edge step at $v$ increases each facet slack vanishing at $v$ by $0$ or $1$.
\item \emph{Common-fan invariance.} Because $P$ and $Q$ share the same outer normal fan, they share the same face lattice, vertex-facet incidences, primitive edge directions, and linear parts of all primitive facet slacks; only the support constants vary between $P$ and $Q$.
\end{enumerate}

The coordinate steps are written $e_x,e_t$ for heights and $f_i$ for side coordinates $y_i$. On a face $F$ we use the direction lattice $M\cap\lin(F-F)$. Faces of smooth polytopes are smooth, and corresponding faces of $P$ and $Q$ share the same normal fan after translation (as seen by perturbing an exposing functional). We write $\Delta_r$ for the standard unit $r$-simplex, realized equivalently either in orthant coordinates $\{u\in\R_{\ge0}^r:\sum_{i=1}^r u_i\le1\}$ or in barycentric mass coordinates $\{y\in\R_{\ge0}^{r+1}:\sum_{i=0}^r y_i=1\}$. Every smooth $r$-simplex is unimodularly equivalent to $a\Delta_r$ for a positive integer $a$: writing its vertices as $0$ and $a_i e_i$, smoothness at $a_i e_i$ forces $a_j/\gcd(a_i,a_j)=1$ for all $j\ne i$, so all edge lengths agree.

\subsection{Averaging boxes}
A \emph{basis box} in $\R^d$ is $B=\sum_{i=1}^d[0,v_i]$ for a lattice basis $(v_i)$ of $\Z^d$. We recall the metric covering argument from~\cite{Zhou}, based on the determinant method of Alon, Buci\'c and Davies~\cite{ABD}, in a form allowing arbitrary translations.

\begin{lem}\label{avg}
A finite convex Minkowski average of translates of unit parallelepipeds on lattice bases covers every coset of the lattice.
\end{lem}
\begin{proof}
Rank zero is immediate; assume $d\ge1$. Translation does not affect coset covering. Write the centered Minkowski average as $\sum_i[-w_i v_i/2,w_i v_i/2]$, retaining separate indices for each basis and assigning each member of a basis its positive averaging weight $w_i$. Pass to lattice coordinates. For $0<s_i\le1$, set $G=\sum_i s_i v_i v_i^{\mathsf T}$. By Cauchy--Binet, $\det G$ is at least the product of the $s_i$ within each basis; taking the weighted average of logarithms gives $\log\det G\ge\sum_i w_i\log s_i$.

For $\varepsilon>0$ minimize $\log\det G-\sum_i(w_i+\varepsilon)\log s_i$ on $(0,1]^N$. The lower bound yields coercivity as any $s_i\to0$. First-order optimality, including the one-sided inequality at $s_i=1$, gives $s_i v_i^{\mathsf T}G^{-1}v_i\le w_i+\varepsilon$ for all $i$. For any $x\in\R^d$, let $y=x-m$ be a residual from a closest lattice point $m\in\Z^d$ in the $G^{-1}$ metric. Comparing $\|y\|_{G^{-1}}^2$ with $\|y\pm v_i\|_{G^{-1}}^2$ yields
\[
  y=\sum_i c_i v_i,\qquad c_i=s_i v_i^{\mathsf T}G^{-1}y,\qquad
  |c_i|\le\frac{w_i+\varepsilon}{2}.
\]
As $\varepsilon\downarrow0$ the coefficients $(c_i)$ remain in the compact box $\prod_i[-(w_i+1)/2,(w_i+1)/2]$, so the possible lattice points $m=x-\sum_i c_i v_i$ lie in a fixed bounded set. Passing to a subsequence on which $m$ is constant and $(c_i)$ converges gives $x-m=\sum_i c_i^* v_i$ with $|c_i^*|\le w_i/2$.
\end{proof}

\begin{prop}[Box criterion]\label{cover}
Let $P,Q$ be full-dimensional lattice polytopes in $M_{\R}$ with the same smooth normal fan, and let $z\in M$. Suppose that at every matched vertex pair, in the incident slack chart on each side, there exist a basis box $B=\sum_{i=1}^d[0,v_i]$ (depending on the vertex) and translates $p+B$ and $q+B$ lying in the respective coordinate images of $P$ and $Q$ such that
\begin{equation}\label{cost}
  p+q+\sum_{i=1}^d v_i\le H
\end{equation}
coordinatewise in the incident slacks. Then $z\in P_M+Q_M$.
\end{prop}
\begin{proof}
By smoothness and the common fan, the inverse slack charts on $P$ and $Q$ have the same unimodular linear part, carrying lattice bases of $\Z^d$ to lattice bases of $M$. In $M_{\R}$ let $c$ be the sum of the centers of the two boxes at a cone $\sigma$. Reflection $u\mapsto c-u$ interchanges the two boxes, and $c$ has incident slack vector equal to the left-hand side of \eqref{cost}. Hence every functional in the normal cone $\sigma$ attains at least as large a value at $c$ as at $z$. Since the normal cones cover $M_{\R}^*$, separation gives $z=\sum_\sigma\lambda_\sigma c_\sigma$ with $\lambda_\sigma\ge0$ and $\sum_\sigma\lambda_\sigma=1$. The Minkowski average of the boxes in $P$ with weights $\lambda_\sigma$ lies in $P$, and its image under $u\mapsto z-u$ lies in $Q$. Lemma~\ref{avg} supplies a lattice point in this average.
\end{proof}

Equivalently, for a primitive outer normal $u$ incident at the matched vertex, write $d_u(z)=h_P(u)+h_Q(u)-\langle u,z\rangle$. If the two ambient boxes are $a+\tilde B$ and $b+\tilde B$ with diagonal sum $D$ in $M$, then \eqref{cost} reads
\[
  d_u(z)+\langle u,D\rangle
  \ge (h_P(u)-\langle u,a\rangle)+(h_Q(u)-\langle u,b\rangle).
\]
Here $a,b$ are the actual origins of the placed boxes, not necessarily the matched vertices; the right-hand side accounts for independent translations.

We call the left-hand side of \eqref{cost} the \emph{cost} of the two placements. Entries of a basis vector $v_i$ may be negative. By convexity, containment of $p+B$ holds if and only if all $2^d$ corners $p+\sum_{i\in S}v_i$ ($S\subseteq\{1,\dots,d\}$) belong to the coordinate image. (In fact, Lemma~\ref{avg} and Proposition~\ref{cover} only require lattice vectors $(v_i)$ linearly independent over $\mathbb Q$, i.e., $|\det|\ge1$, though every local basis constructed below is unimodular.)

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.90cm,y=.90cm,>=stealth, font=\small]
\foreach \d/\m/\p/\name in {0/2/1/P,5.7/3/2/Q}{
\begin{scope}[shift={(\d,0)}]
\draw[ink,thick] (0,0)--(\m,0)--(0,\m)--cycle;
\foreach \i in {0,...,\m}{
\pgfmathtruncatemacro{\lim}{\m-\i}
\foreach \j in {0,...,\lim}{\fill[ink!50] (\i,\j) circle (1.25pt);}}
\draw[teal,very thick,fill=teal!12] (\p,0)--(\p+1,0)--(\p,1)--(\p-1,1)--cycle;
\fill[teal] (\p,.5) circle (2pt);
\draw[teal,->,line width=1.2pt] (\p,0)--(\p+1,0);
\draw[teal,->,line width=1.2pt] (\p,0)--(\p-1,1);
\node[above right,ink] at (.5*\m+.05,.5*\m+.06) {$\name=\m\Delta_2$};
\node[below] at (\p,-.05) {$(\p,0)$};
\end{scope}}
\end{tikzpicture}
\caption{Two placements of the basis $(1,0),(-1,1)$. The dots at the centers have sum $(3,1)$, the cost at the origin. The negative entry in the second step is offset by the starting positions.}
\label{piccost}
\end{figure}

For example, in Figure~\ref{piccost} the starting positions are $(1,0)$ and $(2,0)$, and the two steps sum to $(0,1)$, giving cost $(3,1)$. Other vertices may use completely different bases.

\section{Geometric foundations}\label{geometry}
\subsection{Descending simplices and first sections}
\begin{lem}[Descending simplex]\label{descent}
If $r$ edges at a vertex $w$ of height $h>0$ end on a facet of height zero, then they span a face unimodularly equivalent to $h\Delta_r$. The same holds for edges inside any face of the polytope.
\end{lem}
\begin{proof}
At each bottom endpoint on the facet of height zero, smoothness shows that the reverse primitive step has height increment $1$. In the $r$-face spanned by the $r$ edges at $w$, the height bound gives $\sum_{i=1}^r u_i\le h$ in the edge coordinates at $w$, while all pure endpoints $h e_i$ occur on the bottom facet.
\end{proof}

\begin{lem}[Lifting an edge]\label{lift}
For a facet $t=0$ and $0\le u\le1$, the section $P_u=P\cap\{t=u\}$ is the convex hull of the points $v+u g_v$, where $v$ runs over vertices of the facet and $g_v$ is the primitive step leaving it. Its normal fan in the dual of $\ker t$ coarsens the base fan. A base edge either lifts at $u=1$ to a parallel segment of positive integral length with the same orientation, or its endpoints lift to the same point; in the latter case the base edge and this point span a unit triangle.
\end{lem}
\begin{proof}
Since every leaving edge has integral length at least $1$, each $w_v(u)=v+u g_v$ belongs to $P_u$. All other tight slacks at $v$ remain tight along $v+u g_v$, so the full-dimensional maximizing cone $\sigma_v$ of $v$ on the base lies in the maximizing cone $N_{P_u}(w_v(u))$. Because the cones $\sigma_v$ cover the dual of $\ker t$, every linear objective is maximized at some $w_v(u)$, proving $P_u=\operatorname{conv}\{w_v(u)\}$ and the fan coarsening (with $N_{P_u}(w)=\bigcup_{w_v(u)=w}\sigma_v$, even when $\dim P_1<d-1$). Along a base edge $v v'$, the shared tight slacks keep $w_v(1)-w_{v'}(1)$ parallel to $v-v'$, and the cone inclusions preserve orientation. If $w_v(1)=w_{v'}(1)=:w$, then the two distinct leaving edges intersect at $w$, so $w$ is a vertex of $P$ of height $1$, and Lemma~\ref{descent} shows that the two descents span a unit triangle.
\end{proof}

Notice that a nontrivial merger of maximizing cones under lifting identifies adjacent cones: a generic segment joining interior points of two maximal cones $\sigma_v,\sigma_{v'}\subseteq N_{P_1}(w)$ stays in the relative interior of $N_{P_1}(w)$, so every maximal cone it crosses also maps to $w$.

\begin{cor}[Lifting a simplex]\label{liftsimplex}
If the side slacks of a simplex face have sum $a+\sum_i b_i t_i$ in the containing slacks $t_i$, then at $t=e_j$ the section is precisely the simplex of mass sum $a+b_j$ (with $a+b_j\ge0$). In particular, within a three-face, if a unit triangle $t+v\le1$ at $X=0$ has opposite bound $t+v\le1+qX$ with $q>0$, then the slice $t=1$ contains the segment from $(X,v)=(0,0)$ to $(1,q)$. Along this segment, for any integer $\beta$ with $q\beta\ge2$ (equivalently $q\beta>1$), the expression $\beta v-X$ increases by $1$ at cost
\begin{equation}\label{fee}
  v=\frac{q}{q\beta-1}.
\end{equation}
\end{cor}
\begin{proof}
For each pure vertex of the base simplex, its primitive step releasing $t_j$ stays on all vanishing side slacks and reaches mass $a+b_j\ge0$ at $t=e_j$; convexity gives the full simplex of sum $a+b_j$, and nonnegativity of the side slacks gives equality. In the three-face, lifting the triangle $t+v\le1$ to $X=1$ gives $(X,v,t)=(1,q,1)$; interpolating with $(0,0,1)$ at weight $\lambda=1/(q\beta-1)\in(0,1]$ yields $\beta v-X=1$ at $v=q/(q\beta-1)$.
\end{proof}

\subsection{Simplex coordinates and transfers}\label{mass}
On a simplex face let $y_0,\dots,y_r$ be the primitive slacks at its sides, extended by the adjacent facets. We call them \emph{masses} and index the vertices of the simplex by the label of the unique positive mass. If the containing facets have slacks $x,t$, then
\[
  \sum_{i=0}^r y_i=a_L+b x+c t,
\]
omitting $t$ for a simplex facet. The slopes $b,c$ are integers, as seen in any vertex chart omitting the starting mass. At fixed transverse coordinates the masses give affine coordinates with prescribed sum. A point with only one positive mass is called \emph{pure}. The \emph{pure axes} or \emph{pure polygons} are the faces obtained by setting all other masses to zero.

\begin{lem}[Transfer test]\label{pay}
At a fixed section let $Y$ be a nonzero nonnegative mass vector of the prescribed total. Suppose that for every $j$ with $Y_j>0$ there exists a point of the section with masses $u$ satisfying $u_i\le Y_i$ for all $i\ne j$. Then $Y$ belongs to the section.
\end{lem}
\begin{proof}
Given any linear objective on the masses, choose $j$ maximizing its coefficient among the indices with $Y_j>0$ (nonempty since $Y\ne0$). Moving from $Y$ to the supplied point $u$ preserves total mass and decreases every mass $u_i$ ($i\ne j$), hence can only increase the objective, while zero coordinates stay zero. Separation finishes the proof.
\end{proof}

We say that label $j$ can \emph{transfer} to the other labels in the amounts $u_i$ ($i\ne j$); these amounts may be real. A \emph{receiver} is a label receiving positive mass in a transfer. In particular, a pure point at $j$ works without transfer.

\begin{lem}[One step beyond a full layer]\label{onestep}
Consider a simplex facet with masses $\sum_i y_i=a_L+bx$. Suppose all pure axes extend to height $x=m$ (with $a_L+bm>0$) and some pure axis $j$ ends at $m$.
\begin{enumerate}
\item The terminal facet at the pure $j$-endpoint has the form
\begin{equation}\label{firstbound}
  x\le m+\sum_{i\ne j}\beta_i^j y_i,
\end{equation}
with $\beta_i^j\in\Z_{\ge0}$. The zero-coefficient labels (together with $j$) form the \emph{stopping group} of this facet: by simplicity, they are precisely the labels stopping on it.
\item If some $\beta_i^j>0$, releasing $y_i$ at the pure $j$-endpoint and taking $1/\beta_i^j$ of the primitive step reaches $x=m+1$ at cost $y_i=1/\beta_i^j\le1$. Consequently, two positive integral masses lying in different stopping groups (counting each pure axis reaching $m+1$ as a singleton group) suffice for the section test at $x=m+1$.
\item Across a common-fan family, the stopping group and positive receivers of every terminal facet are fixed (only its constant $m$ may vary). In particular, if a starting label $l$ stops at $x=m$ on some side and $\max x>m$ on that side, one may fix a single label $s\ne l$ outside its group such that, on every side $L$ and at every full layer $m_L$ with $a_L+bm_L>0$, the masses $y_l,y_s\ge1$ suffice at $x=m_L+1$. If $l$ stops at the full layer on neither side, then $l$ lies outside every stopping group and any $s\ne l$ has the same property. If every pure axis reaches the next layer on a side, that layer is full and requires no transfer.
\end{enumerate}
\end{lem}
\begin{proof}
At the pure $j$-endpoint $(x=m,\,y_j=a_L+bm>0)$, the returning edge fixes the coefficient of $x$ at $1$, and smoothness makes $\beta_i^j\in\Z$. Testing the pure $i$-point at $x=m$ gives $\beta_i^j\ge0$, with equality if and only if that pure $i$-endpoint also lies on this facet. The remaining assertions follow immediately from Lemma~\ref{pay} and common-fan invariance: any other stop unable to use $l$ belongs to the group of $l$ and can use $s$. If $l$ reaches the next layer on a side, it is outside every stopping group there and is a positive receiver for each terminal facet; thus the last assertion also follows from Lemma~\ref{pay}.
\end{proof}

\begin{lem}[Turning at integral heights]\label{turn}
Let $K$ be a smooth lattice polygon in lattice coordinates $(s,r)$, and let $F(r)=\max\{s:(s,r)\in K\}$. If $F(r)=B+dr$ for $0\le r\le1$, then for every integer $m\ge1$ attained by $K$,
\[
  F(m)\ge B+dm-\binom{m}{2}.
\]
\end{lem}
\begin{proof}
The breakpoints of $F$ have integral heights. At an interior turn, adjacent primitive upward steps $(a,b)$ and $(a',b')$ satisfy $b,b'>0$ and $ab'-a'b=1$ by smoothness and concavity. The slope $a/b$ therefore drops by $1/(bb')\le1$, so on $[j,j+1]$ it is at least $d-j$. Summing over $j=0,\dots,m-1$ gives the bound. Reflecting in $s$ yields the symmetric left-endpoint bound.
\end{proof}

\subsection{Two levels and lower dimensions}
\begin{lem}[Bundle projection]\label{bundle}
Suppose primitive facet slacks $y_0,\dots,y_s$ on $P$ sum to $A$ and every vertex projects to a vertex of $A\Delta_s$ in these coordinates, with every label represented. Then the fibers at integral masses are lattice polytopes, and all fibers on both $P$ and $Q$ share the same smooth normal fan. If lattice addition holds in the fiber dimension $d-s$, it holds for $P,Q$. This applies in particular whenever the vertices of $P$ lie on only two levels of some facet height.
\end{lem}
\begin{proof}
The case $d=s$ is immediate (fibers are points). Note that $A\ge1$ and every label is represented automatically follow from smoothness and ray incidence. Over $Ae_i$ the vanishing masses cut out a face $B_i$ of dimension $d-s$. At any vertex $v^{(0)}\in B_0$, the $d-s$ non-mass tight facets cut out an $s$-face isomorphic to $A\Delta_s$ containing one matched vertex in each $B_i$, all connected by edges of length $A$ and sharing the exact same normal cone in the dual of the kernel. Thus all $B_i$ share a common smooth fan, and by common-fan invariance the connecting primitive steps $g_i(v^{(0)})$ ($i=1,\dots,s$) from $v^{(0)}\in B_0$ to its matched vertex in $B_i$ are identical on $P$ and $Q$ for each matched base vertex $v^{(0)}$. Grouping any convex combination of vertices by label exhibits the fiber over $y$ as $\sum_i(y_i/A)B_i$; each matched vertex shifts from $v^{(0)}\in B_0$ by $\sum_{i>0}y_i g_i(v^{(0)})$, which is integral when $y\in\Z^{s+1}$. Because the exact same per-vertex steps $g_i(v^{(0)})$ occur on both sides, the sum of two fibers depends only on the total masses. Splitting the target masses integrally into the two prescribed totals and applying lattice addition in the kernel lattice completes the first part.

For the last assertion, let $s$ be the codimension of the top face and $A$ the height. At a top vertex each horizontal primitive step fixes the $s$ top slacks, while each descending primitive step ends on the bottom facet (height decrement $1$ by smoothness there) and releases exactly one top slack. Testing on this tangent basis shows that the $s$ top slacks sum to $A$ minus the height. Each bottom vertex has a single leaving edge ending on the top face, along which exactly one top slack rises to $A$. Together with the height, these $s+1$ slacks satisfy the hypothesis.
\end{proof}

\begin{lem}[Smallest missing corner]\label{smallcorner}
Let $R$ be a lattice polytope in the nonnegative orthant of a lattice chart of rank $k\ge2$. Suppose all proper corners of the unit cube $[0,1]^k$ belong to $R$, while $\one\notin R$. Suppose each coordinate reaches $k-1$ on $R$ (automatic for $k=2$) and every primitive edge step at a vertex of $R$ increases each vanishing coordinate by at most $1$. Then $R=(k-1)\Delta_k$. In the incident slack chart at any smooth corner of a smooth polytope the step hypothesis holds automatically; the coordinate maxima must be checked separately.
\end{lem}
\begin{proof}
Separate $\one$ from $R$ by a linear inequality $c\cdot x\le h<c\cdot\one$. Testing $\one-e_i\in R$ gives $c_i>0$ for all $i$. Without loss of generality let $c_1=\max_i c_i$. For every lattice point $x\in R\cap\Z_{\ge0}^k$ with $S=\{j>1:x_j>0\}$ (including $S=\varnothing$), we have $1\notin S$ and
\[
  c_1 x_1+\sum_{j\in S} c_j \le c\cdot x \le h < c\cdot\one
  = \sum_{j\in S} c_j + \sum_{j\notin S} c_j
  \le \sum_{j\in S} c_j + (k-|S|)c_1.
\]
Dividing by $c_1>0$ and using integrality yields $x_1+|S|\le k-1$. Taking $S=\varnothing$ gives $x_1\le k-1$, while $S\ne\varnothing$ forces $x_1\le k-2$. Since $x_1$ reaches $k-1$ on $R$, its maximum is $k-1$ and is attained uniquely at the vertex $(k-1)e_1$. Every first primitive edge step from $(k-1)e_1$ reaches a lattice point $w\in R$ with $w_j\in\{0,1\}$ for $j>1$, hence $\sum_{i=1}^k w_i = w_1+|S(w)|\le k-1$. Therefore $\sum_{i=1}^k x_i\le k-1$ holds on the entire tangent cone at $(k-1)e_1$, so $R\subseteq (k-1)\Delta_k$. The coordinate maxima $\ge k-1$ force $(k-1)e_j\in R$ for all $j$, whence $R=(k-1)\Delta_k$.
\end{proof}

\begin{prop}\label{low}
Lattice addition holds for pairs with the same smooth normal fan in dimensions at most three~\cite{Zhou}.
\end{prop}
\begin{proof}
Induct on dimension from intervals. Suppose $z\notin P_M+Q_M$; then $z$ is interior, since boundary targets split on corresponding proper faces. Exclude two vertex levels by Lemma~\ref{bundle}. At each matched vertex try the ordinary unit cube. If it fails, a smallest failing coordinate face is a unit triangle or, in dimension three, the whole $2\Delta_3$ by Lemma~\ref{smallcorner}. A simplex has two levels, leaving a unit triangular facet of a three-polytope. Write $\sum y_j=a_L+bx$ with $a_P=1$. A negative slope forces width $1$, and $b=0$ gives two levels of any mass on $P$. Thus $b\ge1$. Target height $H_x=1$ splits using the full layers at $x=0$ and $x=1$. For $H_x\ge2$, choose $s$ by Lemma~\ref{onestep} at $m=1$ and take the basis $e_x,e_x+f_s,f_k$, where $k$ is the remaining nonstarting label. At height $2$ the mass total is at least $3$, supplying both the starting label and $s$, with cost $(2,1,1)$. Proposition~\ref{cover} completes the induction.
\end{proof}

\section{Reduction to marked faces}\label{reduce}
From now on let $d=4$ and suppose $z\in(P+Q)_M$ has no decomposition. Then $z$ is interior by Proposition~\ref{low}, so $H_s\ge1$ for every facet slack $s$. Lemma~\ref{bundle} excludes two vertex levels over any facet on either side; in particular, every facet has width at least $2$ on both sides. We use two auxiliary propositions proved in Appendices~\ref{proj} and~\ref{off}.

\begin{prop}[Narrow projections]\label{narrow}
Each of the following conditions on one summand suffices for a decomposition of $z$:
\begin{enumerate}
\item At least three distinct primitive facet slacks have constant sum $2$. This includes any facet of width $2$ whose opposite face has codimension at least $2$.
\item A facet has width $2$, its opposite face is a facet, and its middle section is a simplex.
\end{enumerate}
\end{prop}

Mark a triangular two-face in the common face lattice if it is unit on at least one side, and mark tetrahedral facets in the same way. At a matched vertex, we say we \emph{provide a box} if we give two placements satisfying Proposition~\ref{cover}.

\begin{prop}\label{unmarked}
At every vertex incident to no marked triangle there is a box.
\end{prop}

\subsection{Incidences}\label{incidences}
If two marked triangles share an edge, their spanning three-face is a marked tetrahedron. Indeed, take one triangle as the unit base on a witnessing side and write its mass sum in the three-face as $1+bu$ in the height $u$. In the second triangle, the edges rising from the common edge preserve the respective vanishing masses and meet where all three vanish, forcing $b=-1$ and height $1$, so the unit tetrahedron is filled. Because this only uses that the second face is triangular on the witnessing side, the two marks may be witnessed on different summands.

On a marked tetrahedron write $\sum y_j=a_L+bx$ with $a_P=1$. A negative slope forces width $1$, and $b=0$ forces two levels of any mass on $P$; hence $b\ge1$. No triangular two-face can use both a tetrahedral edge and the leaving edge, as their rising axes could meet only where the mass sum vanishes. Thus every mark meeting a marked tetrahedron is contained in it. Its transverse width is at least $3$ on either side by Lemma~\ref{lift} and Proposition~\ref{narrow}; the same width bound holds at any simplex facet of positive slope.

At a marked triangle outside marked tetrahedra, both slopes in $\sum y_j=a_L+bx+ct$ are nonnegative (a negative slope produces a unit tetrahedron on the unit side by the same apex argument), and at least one slope is positive (otherwise each mass has width $1$ on the unit side). Two such triangles through one vertex must use complementary pairs of the four incident edges.

\begin{lem}[A zero slope: the first strip]\label{incline}
At a marked triangle outside marked tetrahedra with $b=0$ and $c>0$, the face $t=0$ has an interval above each point of its mass triangle. Across the entire strip $0\le t\le1$, the polytope is described by
\[
  y_j\ge0,\qquad \sum_{j=0}^2 y_j=a_L+ct,\qquad
  0\le x\le B_L+pt+\sum_{j=0}^2 d_j y_j,
\]
with $p,d_j\in\Z$ (possibly negative) and nonnegative upper capacities $B_L+pt+d_j(a_L+ct)\ge0$ at all $j\in\{0,1,2\}$ and $t\in\{0,1\}$. Consequently $H_t\ge3$. Using the mass identity, one may normalize any single $d_j$ to $0$.
\end{lem}
\begin{proof}
On the unit side all vertices at $t=0$ are pure by integrality. Lemma~\ref{bundle} gives three matched intervals on both sides; the connecting edges preserve the unique non-mass tight facet at their upper endpoints, so all three upper endpoints lie on a single far two-face cut out by one global facet. Lifting the six endpoints by Lemma~\ref{lift} keeps the lower endpoints at $x=0$ and the upper endpoints on the same affine bound with nonnegative lengths, giving the stated description by convexity (allowing length zero at $t=1$). If $H_t\le2$, split $H_t$ into zeros and ones, distribute the masses integrally, and split $H_x$ between the two nonnegative integral capacities, whose sum is independent of the mass distribution.
\end{proof}

\subsection{Target-slack lower bounds}
We isolate the finite-set combinatorics used to reserve mass transfers on both summands.

\begin{lem}[Disjoint crossing pairs]\label{pairs}
Let $\mathcal P_1,\mathcal P_2$ be two nontrivial partitions of a finite set of size at least $4$. Then there exist two disjoint pairs, one crossing $\mathcal P_1$ and one crossing $\mathcal P_2$, unless both $\mathcal P_1$ and $\mathcal P_2$ separate the exact same singleton from all remaining elements.
\end{lem}
\begin{proof}
Choose crossing pairs $e_1,e_2$ with minimum overlap. If $e_1=e_2=\{a,b\}$, any spare $c$ cannot be equivalent in $\mathcal P_1$ to both $a$ and $b$, so replacing one element of $e_1$ by $c$ reduces overlap to $1$. If $e_1=\{a,b\}$ and $e_2=\{a,c\}$ share one element, every spare $x$ must be equivalent to $b$ in $\mathcal P_1$ and to $c$ in $\mathcal P_2$ (otherwise $\{b,x\}$ with $e_2$, or $e_1$ with $\{c,x\}$, yields disjoint crossing pairs). Also $c$ must be equivalent to $b$ in $\mathcal P_1$ (otherwise $\{b,c\}$ and $\{a,x\}$ work), and symmetrically $b$ is equivalent to $c$ in $\mathcal P_2$. Hence both partitions isolate $\{a\}$ from all other elements.
\end{proof}

\begin{lem}\label{depth}
At a marked tetrahedron, $H_x\ge5$. At a marked triangle outside marked tetrahedra, $H_x+H_t\ge5$.
\end{lem}
\begin{proof}
A full section needs no reservation. One layer beyond a full section, Lemma~\ref{onestep} allows us to reserve two units in different stopping groups (counting each available pure label as a singleton group) and distribute all remaining masses greedily. Treating the target mass units as distinct elements, Lemma~\ref{pairs} supplies disjoint reservations whenever two one-step sections are used with total target mass at least $4$, except in the common-singleton case.

\st{Tetrahedron} Heights $H_x\le2$ split using the full layers $0$ and $1$. For $H_x=3$ use layers $(1,2)$ (only one reservation needed), and for $H_x=4$ use $(2,2)$. Since each of the four labels has positive target mass, the only exception from Lemma~\ref{pairs} is a common stopping triple stopping at $x=1$ on both sides, with complementary label $i$ and $H_i=1$. The common terminal facet $x\le1+\beta y_i$ on both sides yields $2+\beta-4\ge1$ by interior slack at $z$, so $\beta\ge3$. At $y_i=1$, the full remaining simplex occurs through $x=1+\beta\ge4$ by releasing $y_i$ from the triple endpoints and interpolating with the base. Putting $x=4,y_i=1$ on one side and $x=0,y_i=0$ (the full base) on the partner gives a decomposition.

\st{Triangle} On any pure polygon $D_j$ missing $(1,1)$, Lemma~\ref{smallcorner} gives the unit triangle. Because the slopes are nonnegative (Section~\ref{incidences}), the opposite edge lies in a facet distinct from $y_j=0$. Its equation can be written
\[
  x+t\le 1+\sum_{r\ne j}\beta_r y_r,
\]
with integral $\beta_r$. Testing the pure $r$-points at $(1,0)$ gives $\beta_r\ge0$, and the width of at least $2$ in $x$ forces at least one $\beta_r>0$. Zero labels share the same terminal facet and unit pure triangle. Releasing a positive receiver $y_r$ by $1/\beta_r$ of its step at $(1,0)$ and $(0,1)$ yields points at $(2,0)$ and $(0,2)$ with $y_r=1/\beta_r\le1$; their midpoint lies at $(1,1)$ with the same mass cost. Thus the reservation rule applies at $(1,1)$. Height sums $H_x+H_t\in\{2,3\}$ need at most one reservation, and $(H_x,H_t)=(2,2)$ uses $(1,1)$ on both sides.

For $(H_x,H_t)=(3,1)$, Lemma~\ref{incline} gives $b>0$; try $(2,0)$ and $(1,1)$. If $\max_{t=0}x=1$ on either side, its two full end triangles give $x\le1+pt$ with $p\ge1$ by ambient width; lifting the far endpoints and interpolating with $(0,1)$ gives a full section at $(2,1)$ on that side, which pairs with $(1,0)$ on the partner. Otherwise $(2,0)$ obeys the reservation rule by Lemma~\ref{onestep}. Exchange $x$ and $t$ for $(1,3)$. Every two-reservation case has total target mass at least $4$.

In the remaining Lemma~\ref{pairs} exception for $(2,2)$, $(3,1)$, or $(1,3)$, there is a common stopping class of two labels with complementary label $i$ and $H_i=1$. The mixed section $(1,1)$ witnesses the facet $x+t\le1+\beta y_i$ on one side. On the partner side, by common-fan invariance, the matched pure $x$-axis (or $t$-axis for $(1,3)$) of each class member ends on this exact same facet, whose constant must also be $1$ because that class stops at height $1$ there. Interior slack of $2+\beta y_i-x-t$ at $H_x+H_t=4,H_i=1$ forces $\beta\ge3$. On the mixed side, for each other label $j\ne i$, setting $y_i=1$ with all remaining mass on $j$ is feasible at $(0,0)$, $(1+\beta,0)$, and $(0,1+\beta)$ (via the releasing steps), hence throughout $\{x+t\le4\}$. Putting all target heights $(H_x,H_t)$ and the unit $y_i=1$ on that side and the full origin section on the partner yields a decomposition.
\end{proof}

\section{Exact transfer criteria}\label{criteria}
\subsection{Several height coordinates}
We formulate a single exact test covering both simplex facets and intersections of two triangles. In a smooth lattice polytope take a vertex chart of incident facet slacks $(x_1,\dots,x_p,y_1,\dots,y_s)$ and set $X=\sum_{i=1}^p x_i$. Suppose the face $y=0$ is the simplex $X\le m$ ($m\in\Z_{\ge1}$) with opposite facet slack
\[
  W=m-X+\sum_{r=1}^s\beta_r y_r,\qquad \beta_r\in\Z_{\ge0}.
\]
Let $z\in\R^p$ satisfy $z_i\ge1$ and $\sum_{i=1}^p z_i=m+2$, and let $Y\in\R^s$ have every coordinate $Y_r\in\{0\}\cup[1,\infty)$ such that the total budget $B=\sum_{r=1}^s\beta_r Y_r$ is an integer. Let $F$ be the face obtained by setting $y_r=0$ whenever $Y_r=0$.

\begin{lem}[Several height coordinates]\label{multi}
There exists a point of the polytope with $x=z$ and $y\le Y$ if and only if
\[
  B=\sum_{r=1}^s\beta_r Y_r\ge2,\qquad
  \max_F X\ge m+2,\qquad
  \text{and}\quad \max_{F\cap\{W=0\}} X\ge m+2\quad\text{if }B=2.
\]
\end{lem}
\begin{proof}
Necessity follows from $0\le W\le B-2$ at any feasible point. For sufficiency, consider $S+\bigl(\{0\}\times\R_{\ge0}^s\bigr)$, where $S$ is the slice $F\cap\{X=m+2\}$. By separation it suffices, for every linear functional $c\cdot x-d\cdot y$ bounded above on this sum (necessarily $d\ge0$), to find a point of $S$ attaining at least $c\cdot z-d\cdot Y$.

Choose $j$ maximizing $c_j$ and start at the vertex $v_0=(m e_j,0)$, whose incident slacks are $W$, all $y_r$, and $x_i$ ($i\ne j$). Let $U=\{r:\beta_r Y_r>0\}$. If some $r\in U$ has $\beta_r\ge2$, taking $2/\beta_r\le1$ of the primitive step releasing $y_r$ reaches $X=m+2$ with $x=(m+2)e_j$ ($x_i=0\le z_i$ for $i\ne j$), $y_r=2/\beta_r\le1\le Y_r$, and all other $y_k=0$, finishing the proof.

Otherwise $\beta_r=1$ for all $r\in U$. Choose $r\in U$ minimizing $d_r$ and release $y_r$ by one primitive step. Since $W=0$ and all other incident slacks stay $0$, this reaches $X=m+1$ with $y_r=1$. If the edge continues past $X=m+1$, take one further unit step along it to reach $X=m+2$ with $y_r=2$ and $W=0$. Otherwise the point $v_1$ at $X=m+1$ is a smooth vertex of $F\cap\{W=0\}$; by hypothesis there is an ascending edge leaving $v_1$ in $F$, and in $F\cap\{W=0\}$ when $B=2$. Along its primitive step, $\Delta X\in\Z_{\ge1}$, so fraction $\lambda=1/\Delta X\le1$ reaches $X=m+2$. By the smooth vertex step property at $v_1$, every slack vanishing at $v_1$ increases by at most $1$: thus $x_i\le1\le z_i$ ($i\ne j$), $y_k\le1\le Y_k$ for $k\ne r$ with $Y_k\ge1$ (and $y_k=0$ when $Y_k=0$), and $W\le1$ (with $W=0$ when $B=2$).

In both subcases $c\cdot x\ge c\cdot z$. Moreover, since $\beta_k y_k=0$ for all $k\notin U$ and $\beta_i=1$ for $i\in U$, we have $\sum_{i\in U} y_i = X-m+W = 2+W$. Because $B\in\Z$, $B>2$ implies $B\ge3\ge2+W$, while $B=2$ has $W=0$; thus $\sum_{i\in U}y_i\le B$. Since $d_i-d_r\ge0$ and $y_i\le Y_i$ for $i\in U\setminus\{r\}$,
\[
  \sum_{i\in U} d_i y_i
  = d_r\sum_{i\in U} y_i + \sum_{i\in U\setminus\{r\}}(d_i-d_r)y_i
  \le d_r B + \sum_{i\in U\setminus\{r\}}(d_i-d_r)Y_i
  = \sum_{i\in U} d_i Y_i.
\]
All coordinates $k\notin U$ satisfy $y_k\le Y_k$ individually, completing the proof.
\end{proof}

\subsection{The two-layer group criterion}
Let a smooth polytope (of arbitrary dimension) have a simplex facet with masses $\sum y_j=a+bx$ ($a,b\ge1$) whose layer at $x=m\in\Z_{\ge1}$ is full. For an integral mass vector $Y$ at $x=m+2$, set $S=\{j:Y_j>0\}$ and let $F_S$ be the face $\{y_j=0:j\notin S\}$. Recall that a stopping group $C$ at $m$ is the zero-coefficient set of a terminal facet \eqref{firstbound}.

\begin{lem}[Two-layer criterion]\label{threeunits}
The integral distribution $Y$ occurs at $x=m+2$ if and only if $\max_{F_S}x\ge m+2$ and, for every group $C$ stopping at $m$,
\[
  B_C=\sum_{r\notin C}\beta_r Y_r\ge2,
\]
with the additional condition that when $B_C=2$ the terminal facet of $C$ reaches height $m+2$ within $F_S$.
\end{lem}
\begin{proof}
Necessity follows directly from \eqref{firstbound}. (Note that any stopping group $C$ disjoint from $S$ automatically satisfies $B_C\ge\sum_{r\in S}Y_r=a+b(m+2)\ge4$, so the $B_C=2$ test only arises when $C\cap S\ne\varnothing$.) For sufficiency, test each $j\in S$ via Lemma~\ref{pay}. If the pure $j$-axis reaches $m+2$, use the pure point. If it ends at $m+1$, follow an ascending edge in $F_S$ from that vertex to $x=m+2$; by integrality $Y_k\ge1$ for $k\in S$, and the smooth vertex step property uses at most $1$ unit on each other label in $S$. If it stops at $m$, apply Lemma~\ref{multi} with $p=1$ in the chart omitting $y_j$.
\end{proof}

\subsection{Two prescribed masses at a terminal axis}
Retain the simplex-facet setting in dimension at least $3$ with $a,b\ge1$; the layer $x=1$ is full by Corollary~\ref{liftsimplex}.

\begin{lem}[Two prescribed masses]\label{twomass}
At the end of the pure $l$-axis, write its terminal slack as $W=D-x+\sum_{r\ne l}\alpha_r y_r$. For any two distinct nonstarting labels $i,h$, with $y_i=y_h=1$ and all other nonstarting masses zero, every height from $1$ through
\[
  D+\alpha_i+\alpha_h-1
\]
is available. The final subtraction of $1$ can be omitted if the unit square in $(y_i,y_h)$ occurs on $W=0$.
\end{lem}
\begin{proof}
Height $1$ is full. Restrict to the three-face using labels $l,i,h$. If the unit square in $(y_i,y_h)$ lies in $W=0$, its corner $(y_i,y_h)=(1,1)$ attains $x=D+\alpha_i+\alpha_h$. Otherwise Lemma~\ref{smallcorner} gives a unit triangle on $W=0$ with opposite bound $y_i+y_h\le1+qW$. Testing $(x,y_i,y_h)=(1,1,1)$ gives $2\le1+qW(1,1,1)$, forcing both $W(1,1,1)\ge1$ and $q\ge1$. Lifting this unit triangle to $W=1$ yields $(W,y_i,y_h)=(1,1,q)$ (by Corollary~\ref{liftsimplex}, since $q\ge1$); the convex combination $(1-1/q)(0,1,0)+(1/q)(1,1,q)=(1/q,1,1)$ supplies $y_i=y_h=1$ at $W=1/q$, i.e., height $D+\alpha_i+\alpha_h-1/q$. Interpolating with height $1$ covers every height through $D+\alpha_i+\alpha_h-1$.
\end{proof}

\section{Local placements at a marked tetrahedron}\label{tetra}
At a marked tetrahedron write $\sum_{j=0}^3 y_j=a_L+bx$, with $a_P=1$ and $b\ge1$. For a starting label $l$ omit $y_l$, and abbreviate $e=e_x$. Unless otherwise specified, we use the basis from $0$:
\begin{equation}\label{ordinary}
  e,\quad e+f_i,\quad e+f_h,\quad f_k,
  \qquad \{i,h,k\}=\{0,1,2,3\}\setminus\{l\},
\end{equation}
of cost $3$ in $x$ and $1$ in each recorded mass. We choose $k$ so that the mass permitted to vanish at $x=3$ causes no obstruction.

A \emph{group} consists of labels sharing the same terminal facet on their pure axes; it is \emph{active} if it stops at $x=1$ on at least one side. By Lemma~\ref{onestep}, an active group $C$ has common terminal inequality
\begin{equation}\label{term}
  x\le D_L+\sum_{r\notin C}\beta_r y_r,\qquad \beta_r\in\Z_{\ge1},
\end{equation}
on both sides, and $|C|\le3$ by width. At $x=2$, Lemma~\ref{pay} and Lemma~\ref{onestep} show that every integral distribution occurs unless its support lies inside a single group stopping at $1$. At any pure axis ending at $x=2$, the terminal inequality $x\le2+\sum\alpha_r y_r$ has $\alpha_r\ge0$ (test $1$ unit on each other label with the rest on the stopped label) and some $\alpha_r>0$ by width, so a unit on a positive receiver suffices at $x=3$.

For any active group $C$, releasing $y_r$ ($r\notin C$) from the group endpoints and interpolating with the base yields the full simplex on $C$ with outside masses $0$ through $x=D_L$, and with a single outside unit on $r$ through $x=D_L+\beta_r$. Consequently
\begin{equation}\label{outside}
  \sum_{r\notin C} H_r\ge3.
\end{equation}
Otherwise the at most two outside units split with at most one per side; the two available height intervals $[0,D_L+\sum_{r\notin C}\beta_r y_r^{(L)}]$ have sum containing $H_x$ by \eqref{term}, so splitting $H_x$ and distributing the remaining masses on $C$ decomposes $z$.

We also isolate a global decomposition lemma shared by Sections~\ref{tetra} and~\ref{triple}.

\begin{lem}[All-one target masses at a terminal marked tetrahedron]\label{allone}
At a marked tetrahedron $x=0$ with $\sum y_j=a_L+bx$, suppose the pure $l$-axis has terminal slack $R=D_L-x+\sum_{r\ne l}\alpha_r y_r$ cutting out a marked tetrahedron, and suppose $H_r=1$ for all $r\ne l$. If on one side $L_0\in\{P,Q\}$ we have
\[
  a_{L_0}+b\ge3 \qquad\text{and}\qquad D_{L_0}+\sum_{r\ne l}\alpha_r\le5,
\]
then $z\in P_M+Q_M$.
\end{lem}
\begin{proof}
Let $L_1$ be the other summand. Since $R=0$ is a marked tetrahedron, Lemma~\ref{depth} gives
\[
  5\le H_R = D_{L_0}+D_{L_1}-H_x+\sum_{r\ne l}\alpha_r \le 5+D_{L_1}-H_x,
\]
whence $H_x\le D_{L_1}$. Place $(x,y_{\ne l})=(1;1,1,1)$ on $L_0$ (valid in the full first layer since $y_l=a_{L_0}+b-3\ge0$) and $(H_x-1;0,0,0)$ on the pure $l$-axis of $L_1$ (valid since $0\le H_x-1<D_{L_1}$ from $1\le H_x\le D_{L_1}$).
\end{proof}

\subsection{Choosing the two shears}
In \eqref{ordinary} the only nontrivial checks at $x=3$ are the two-mass corner of Lemma~\ref{twomass} and the all-positive corner ($y_i=y_h=y_k=1$).

\st{All four labels positive} The full polytope reaches $x=3$ by width. For $b=1$ with no active triple, Lemma~\ref{threeunits} at $m=1$ supplies $(y_i,y_h,y_k)=(1,1,1)$ unless $l$ belongs to a pair $C$ stopping at $1$ with both outside coefficients equal to $1$: indeed, for such a pair $C$, $W+\sum_{r\in C}y_r=a_L+1$, so $a_L\ge2$ by Proposition~\ref{narrow}(1); if $l\notin C$, then $y_l=a_L\ge2$ supplies $B_C\ge3$. For $b\ge2$ we use this test only at an active singleton $l$, where $y_l=a_L+3b-3\ge4$ supplies every other group.

\st{A translated box template} Consider the translated placement
\begin{equation}\label{asym}
  e,\quad e+f_i,\quad f_h,\quad f_k
  \qquad\text{from }e\text{ on }P,\quad 0\text{ on }Q,
\end{equation}
which has the same cost $(3,1,1,1)$ and tests heights $\{1,2,3\}$ on $P$ and $\{0,1,2\}$ on $Q$, with $y_i=1$ at the top height of each side.

Suppose $b=1$, $a_Q\ge2$, no triple is active, and $l$ is active with $D_P\ge2$. Choose $i$ outside the group of $l$ and use \eqref{asym}. On $Q$, $y_l\ge a_Q-2\ge0$ at $x=0$, and both $l,i$ are positive at $x=2$. On $P$, at $x=2$ either $l$ is positive or all three other labels are positive, so the height-two rule applies. At $x=3$ on $P$: with $i$ alone use the full section at $y_i=1$ from \eqref{term} (which reaches $D_P+\beta_i\ge3$); with a second mass use Lemma~\ref{twomass} if both coefficients are positive, or \eqref{term} again if the second label lies in the group of $l$; with all three masses use the all-positive test above (since $D_P\ge2$ rules out an exceptional pair stopping at $1$ on $P$).

\st{An active singleton} Assume either $b=1$ with no active triple, or $b\ge2$ with $H_i=H_h=H_k=1$. Try \eqref{ordinary}. At $x=2$, either $l$ occurs with another label or $a_L=b=1$ and all three others occur (no active triple). By Lemma~\ref{twomass}, a pair $\{i,h\}$ can fail at $x=3$ on a side only if $D_L=\alpha_i=\alpha_h=1$ and its terminal square on $W=0$ is missing. Choose a pair avoiding this on both sides.

If no pair remains, two distinct pairs are forbidden, covering all three nonstarting labels; hence $\alpha_i=\alpha_h=\alpha_k=1$ and the two unit triangles share an edge in the common face lattice, so $W=0$ is a marked tetrahedron (Section~\ref{incidences}).
\begin{itemize}
\item For $b=1$, $0\le W=a_L+D_L-y_l\le a_L+D_L$ bounds the transverse width of the marked tetrahedron $W=0$, so Section~\ref{incidences} gives $a_L+D_L\ge3$ on both sides. Since $a_P=1$, this forces $D_P\ge2$, whence $D_Q=1$ and $a_Q\ge2$; \eqref{asym} now applies.
\item For $b\ge2$, the witnessing side $L_0$ has $D_{L_0}=1$, $a_{L_0}+b\ge3$, and $D_{L_0}+\sum_{r\ne l}\alpha_r=4\le5$, so Lemma~\ref{allone} decomposes $z$.
\end{itemize}

\st{Completing $b\ge2$} Start both boxes at $e$ with steps $f_i,f_h,f_k,e$ (cost $(3,1,1,1)$). Height $1$ holds all three units ($a_L+b\ge3$). If the $l$-axis reaches $2$ on both sides, height $2$ works since $y_l\ge a_L+2b-3\ge2$. Otherwise $l$ is active; if some $i$ outside its group has $H_i\ge2$, replace the fourth step by $e+f_i$ (cost $2$ on $i$), so $l,i$ are both positive at $x=2$. By \eqref{outside}, the only remaining case is an active singleton with $H_i=H_h=H_k=1$, treated above.

\st{Completing $b=1$ without an active triple} If $l$ belongs to an active pair, take its two outsiders as $i,h$. If both coefficients equal $1$, then $a_L\ge2$ on the side stopping at $1$ (by the pair exclusion above), so $D_P\ge2$, $a_Q\ge2$, and \eqref{asym} works. Otherwise \eqref{ordinary} works by Lemma~\ref{twomass} and the all-positive test (at $x=2$ an outsider occurs, and if $l$ vanishes all three others occur).

Finally suppose $l$ is not active (both $l$-axes reach $2$). At most one active pair lies among the other three labels; choose $k$ from it if present, and avoid at most one choice of $k$ (common to both sides) that would kill the unique positive receiver at a length-$2$ axis of $l$. Then releasing that preserved receiver gives $\max_{\{y_k=0\}}x\ge3$ on both sides. In \eqref{ordinary}, at $x=3$ with $y_k=0$, every group stopping at $1$ meets $\{l,i,h\}$ in at most one label (and omits $l$), so its budget is at least $y_l+1\ge3$ (or $\ge y_l+2\ge4$ if $C=\{k\}$). Lemma~\ref{threeunits} applies, and the all-positive test settles the last corner.

\section{Marked tetrahedra: a group of three}\label{triple}
Throughout this section $b=1$, $C=\{j,h,k\}$ is the active triple, and $i$ is the remaining label. The terminal slack of $C$ is $W_C=D_L+\beta y_i-x$ ($\beta\ge1$). Let $E_L$ be the length of the pure $i$-axis, and set $Y=y_j+y_h+y_k$. By \eqref{outside}, $H_i\ge3$. By \eqref{term} and the first releasing steps, all distributions on $C$ occur for $y_i\in\{0,1\}$ through $x=D_L+\beta y_i$.

\st{A width-two exclusion} If on a side with $a_L=1$ the pure $i$-axis stops at $E_L=1$ with all three coefficients equal to $1$, its terminal slack is $R=2-y_i$. Its opposite ends in $y_i$ are facets, and the middle slice $y_i=1$ is the simplex $Y=x\le D_L+\beta$, so Proposition~\ref{narrow}(2) decomposes $z$. We exclude this.

\subsection{When the triple stops later on the unit side}
If some side with $a_L=1$ has $D_L=1$, name it $P$ and go to Section~\ref{triple-one}. Otherwise $D_P\ge2$, $D_Q=1$, and $a_Q\ge2$.

At each member of $C$, use \eqref{asym} shearing toward $i$. The full sections at $y_i=0,1$ supply heights up to $2,3$ on $P$ and $1,2$ on $Q$.

At $i$, if $E_P\ge2$, use \eqref{asym} again, shearing toward a member $h\in C$ with positive coefficient at $i$ if $E_P=2$. On $P$ the second layer is full, and on $Q$ both $i,h$ are positive at $x=2$; at $x=3$ on $P$, the pure $i$-point or its first $h$-release handles $i$, while $C$ uses $y_i=1$.

If $E_P=1$, the width-two exclusion gives some $\alpha_h\ge2$. Use \eqref{ordinary} shearing toward $h,j$. At $x=2$ a member of $C$ occurs, and $y_i\ge1$ on $Q$. At $x=3$, Lemma~\ref{twomass} handles the two-mass corner. For all three group masses equal to $1$, Lemma~\ref{threeunits} applies except possibly on $Q$ when $\beta=1$ and $a_Q=2$ (giving $B_C=y_i=2$). In that equality case we need $W_C=0$ to reach $x=3$: on the smooth two-face on $i,h$, $(u,v)=(y_i,y_h)$ are lattice coordinates (as $y_i=2+x-y_h$), with $W_C=3-v$. The upper bound $F(v)=\max u$ has $F(0)=2+E_Q$ and initial slope $\alpha_h-1\ge1$. Since $v=3$ is attained at the pure $h$-endpoint $(x=1,y_i=0)$, Lemma~\ref{turn} gives $F(3)\ge2+E_Q+3(\alpha_h-1)-3\ge3$, putting $(F(3),3)$ on $W_C=0$ at $x=F(3)+1\ge4>3$.

\subsection{When the unit base stops at one}\label{triple-one}
Now $D_P=1$, and $\beta\ge2$ (otherwise $W_C+Y=2$ on $P$, contrary to Proposition~\ref{narrow}(1)). On both sides, every distribution on $C$ with $y_i=2$ occurs for $1\le x\le4$: in each smooth two-face on $i$ and $r\in C$, Lemma~\ref{turn} at $y_i=2$ gives upper height at least $D_L+2\beta-1\ge4$, and convexity fills the simplex.

At a member of $C$, writing $j,k$ for the other two members, use
\[
  e+f_i,\quad e+f_j,\quad 2e+f_i,\quad f_k
\]
from $0$ on both sides (cost $4$ in $x$, $2$ in $i$, $1$ in $j,k$; permitted by $H_x\ge5$ and $H_i\ge3$). At $y_i=0,1,2$ the maximum heights are $1,3,4$ respectively, covered by the full sections above.

\st{The outside vertex $i$} Write $R=E_L-x+\sum_{r\in C}\alpha_r y_r$ and $E=\min(E_P,E_Q)$. Testing $x=3,y_i=1$ with pure label $r\in C$ gives $\alpha_r\ge1$ if $E\le2$, and $\alpha_r\ge0$ if $E=3$ (with some $\alpha_r>0$ since $x=4$ is reached).

If $E\ge2$, use $e$ and $e+f_r$ ($r\in C$) from $0$ (cost $4$ in $x$, $1$ in each $r\in C$). At $x=2,3,4$ we have $y_i\ge1,1,2$, so the height-two rule and full sections at $y_i=1,2$ cover $C$. For $i$, its pure point or one release works except possibly at $x=4$ with $E_L=2$, where all three capacities are $1$, every $\alpha_r\ge1$ (budget $\ge3$), and the full polytope reaches $x=4$; Lemma~\ref{multi} ($p=1,m=2$) supplies this transfer.

Now suppose $E=1$. Order $h,j,k\in C$ so that $\alpha_h\ge\alpha_j\ge\alpha_k\ge1$. If $\alpha_h\ge2$, take
\begin{equation}\label{fourbox}
  e,\quad e+f_j,\quad 2e+f_h,\quad f_k
\end{equation}
from $0$ on both sides (cost $4$ in $x$, $1$ in $C$). In the all-one case $\alpha_h=\alpha_j=\alpha_k=1$, the width-two exclusion forces $E_P\ge2$, $E_Q=1$, $a_Q\ge2$; take instead
\begin{equation}\label{fivebox}
  e,\quad e+f_j,\quad e+f_h,\quad f_k
  \qquad\text{from }e\text{ on }P,\quad 0\text{ on }Q
\end{equation}
(cost $4$ in $x$, $1$ in $C$). In both boxes, at $x=2$ either $i$ is pure and available or both $i$ and $C$ occur; at $x=3,4$ we have $y_i\ge1,2$. Below the top height $T_L$ ($4$, or $3$ on $Q$ in \eqref{fivebox}), $i$ uses its pure point or one release (using $h$ at $x=3$ in \eqref{fourbox}).

At height $T_L$, both sheared masses $h,j$ are present. Lemma~\ref{twomass} settles the transfer from $i$ except in equality $E_L+\alpha_h+\alpha_j=T_L$, where it suffices to find the $(y_h,y_j)$-unit square on $R=0$. For $(\alpha_h,\alpha_j,\alpha_k)=(2,1,1)$, equality requires $E_L=1$; a unit side ($a_L=1$) cannot obstruct either pair containing $h$, because in the smooth two-face on $i,j$ ($j$ low) we have $R=2-y_i$, $y_i=2$ is attained at the pure $i$-endpoint $(x=1,y_j=0)$, and $y_j$ starts at $1+D_L$ with initial slope $\beta-1$, so Lemma~\ref{turn} bounds the $j$-edge on $R=0$ by $D_L+2\beta-2\ge3$ from below. Hence, if no pair works on both sides, pigeonhole (2 pairs with only $Q$ able to obstruct in $(2,1,1)$; 3 pairs and at most 2 testing sides in $(1,1,1)$) yields a testing side with two missing squares on $R=0$, forcing $R=0$ to be a unit tetrahedron $Y\le1+qR$.

On that witnessing side, $q\ge2$: in $(1,1,1)$, $q=1$ would give $x\le E_L+1\le3$, contradicting that $L$ reaches $x=4$ (first paragraph of Section~\ref{triple-one}); in $(2,1,1)$, testing the full section point $(x=3,y_i=1,y_h=0,Y=a_L+2)$ gives $R=a_L$ and $a_L+2\le1+qa_L$, again forcing $q\ge2$.

\st{An exceptional tetrahedron} Suppose we are in the all-one case and some witnessing side $L$ has $a_L+E_L=3$. Write $u=y_i$, so $R=3-u$ and every vertex of $L$ has $u\in\{0,1,2,3\}$. At $u=0,1$, every feasible $x\in[0,D_L+\beta u]$ has the full group simplex by \eqref{term}; at $u=2,3$, the base and first lift of the tetrahedron $R=0$ give every distribution of $Y\le1+qR$ with $x=E_L+Y-R$. For any point $(x,u)$ in the projection $\pi(L)$, interpolating the projected vertices with identical group proportions produces every distribution of total $Y=a_L+x-u$ (with all active vertices having $Y=0$ when $Y=0$). Thus every boundary edge of $\pi(L)$ except $Y=0$ (which lifts to the pure $i$-axis) pulls back to a facet of $L$. By common-fan invariance the partner $L'$ has the same pullback facets, so $\pi(L')$ equals the $(x,u)$-image of the smooth two-face $F_j(L')=\{y_h=y_k=0\}$. Since $(x,u)$ are the incident facet slacks of $F_j$ at its pure $j$-vertex, they form lattice coordinates with common linear parts on $P$ and $Q$. Applying Proposition~\ref{low} to the projected polygons and distributing the remaining group masses integrally decomposes $z$.

\st{Remaining tetrahedral case} Otherwise the witnessing side is $Q$, with $E_Q=1$ and $a_Q\ge2$ (and $a_Q\ge3$ in \eqref{fivebox}). If $H_j=H_h=H_k=1$, then $a_Q+1\ge3$ and $E_Q+\sum_{r\in C}\alpha_r\le5$, so Lemma~\ref{allone} decomposes $z$.

Otherwise some $s\in C$ has $H_s\ge2$. Translate the box \eqref{fourbox} or \eqref{fivebox} on $Q$ alone by $f_s$ (cost $2$ on $s$). The lower bounds on $a_Q$ preserve $y_i\ge1,2$ at $x=3,4$ (and $y_i\ge0$ at $x=0,1$, while $y_i\ge1$ at $x=2$). At $x=T_Q$, the transfer from $i$ now has capacities at least one unit each on $h,j,s$ (counting repetitions). Because $1+q\ge3$, the full layer $R=1$ of the tetrahedron $R=0$ holds these three units and reaches height $E_Q+\alpha_h+\alpha_j+\alpha_s-1=T_Q+\alpha_s-1\ge T_Q$. Interpolating with the pure $i$-endpoint $(x=1,Y=0)$ covers every corner at $T_Q$ on $Q$. Moreover, on $P$ either $E_P+\alpha_h+\alpha_j>4=T_P$ (so Lemma~\ref{twomass} already covers $T_P$), or equality holds---$E_P=1$ in $(2,1,1)$ or $E_P=2$ in \eqref{fivebox}---in which case $R=0$ on $P$ is $m_P\Delta_3$ with $m_P\ge2$ (by the bound above in $(2,1,1)$, and because $m_P=1$ with $E_P=2$ would make $P$ a witnessing side with $a_P+E_P=3$), so the $(h,j)$-square lies in $R=0$ on $P$. This completes the marked-tetrahedron case.

\section{Local placements at two complementary marked triangles}\label{meeting}
Consider a vertex on two marked triangles outside marked tetrahedra. Their pairs of edges are complementary. Write $x_1,x_2,y_1,y_2$ for the incident slacks and $X=x_1+x_2$, $Y=y_1+y_2$. The opposite slacks are
\begin{equation}\label{eqmeet}
  U=A_L-Y+b_1 x_1+b_2 x_2,\qquad V=B_L-X+d_1 y_1+d_2 y_2,
\end{equation}
where each of $A_L,B_L$ equals $1$ on at least one side, and the slopes satisfy $b_1,b_2,d_1,d_2\in\Z_{\ge0}$ with $b_1+b_2>0$ and $d_1+d_2>0$. We suppress $L$ in single-side arguments.

\begin{lem}\label{strip}
If $d_1=0$ and $d_2=d>0$, put $r=y_2$. For $0\le r\le1$ the polytope is given by
\[
  x_1,x_2\ge0,\qquad X\le B+dr,\qquad 0\le y_1\le A-r+b_1 x_1+b_2 x_2.
\]
Consequently $H_r\ge3$. Symmetrically, if $b_1=0$ and $b_2>0$, then $H_{x_2}\ge3$.
\end{lem}
\begin{proof}
Apply Lemma~\ref{incline} with the far endpoint of the interval given by $U=0$.
\end{proof}

We record two reusable two-dimensional lemmas.

\begin{lem}[Corner square in a smooth polygon]\label{polysq}
Let $K$ be a smooth lattice polygon in lattice coordinates $(s,r)$ containing the origin, with coordinate axes ending at $B,A\ge1$ and next bounds $s\le B+dr$ and $r\le A+cs$ ($c,d\ge1$). Then $K$ contains $[0,B+d]\times\{1\}$, $\{1\}\times[0,A+c]$, and $[1,2]^2$, together with points $(s,2)$ having $s\ge B+2d-1$ and $(2,r)$ having $r\ge A+2c-1$.
\end{lem}
\begin{proof}
Lifting the two axes gives $[0,B+d]\times\{1\}$ and $\{1\}\times[0,A+c]$; since $A+c\ge2$ and $B+d\ge2$, both $r=2$ and $s=2$ are attained. Lemma~\ref{turn} gives $s\ge B+2d-1\ge2$ at $r=2$ and $r\ge A+2c-1\ge2$ at $s=2$. Horizontally bracketing $(2,2)$ between $(1,2)$ and $(B+2d-1,2)$ gives $[1,2]^2\subseteq K$ by convexity.
\end{proof}

When each pair in \eqref{eqmeet} has a zero slope, permute indices so that $b_1=d_1=0$, $b_2=c\ge1$, $d_2=d\ge1$, and set
\begin{equation}\label{double}
  (s,u,r,v)=(x_2,x_1,y_2,y_1),\qquad U=A+cs-r-v,\qquad V=B+dr-s-u.
\end{equation}

\begin{lem}[Four-polygon rectangles]\label{fourpoly}
In the setting of \eqref{double}, the four two-faces obtained by independently fixing $u=0$ or $V=0$ and $v=0$ or $U=0$ are smooth polygons in lattice coordinates $(s,r)$ satisfying the hypotheses of Lemma~\ref{polysq}. Consequently, whenever $(s,r)$ belongs to all four polygons, the entire rectangle
\begin{equation}\label{rect}
  0\le u\le B+dr-s,\qquad 0\le v\le A+cs-r
\end{equation}
occurs in the polytope; interpolating two endpoints with the same choice of $u$ or $v$ gives the corresponding segment.
\end{lem}
\begin{proof}
By Lemma~\ref{strip} applied in both directions, $(s,u,r,v)=(0,B,0,A)$ is a vertex with tight facets $s,r,V,U$. Each of the four choices specifies two tight facets at one of the four corners over $(s,r)=(0,0)$, cutting out a smooth two-face on which $(s,r)$ are lattice coordinates by substitution. Along $V=0$ (resp.\ $U=0$) the bound $s\le B+dr$ (resp.\ $r\le A+cs$) comes from $u\ge0$ (resp.\ $v\ge0$). Convexity over the four corners yields \eqref{rect}.
\end{proof}

\begin{prop}\label{common}
Every common vertex of two complementary marked triangles outside marked tetrahedra admits a box.
\end{prop}
\begin{proof}
\st{No zero slope} In every pure plane $(x_i,y_j)$, Lemma~\ref{polysq} gives $[1,2]^2$. Mixing the four planes independently gives all distributions with $1\le X,Y\le2$. By Lemma~\ref{depth}, rename indices so that $H_{x_1}\ge2$ and $H_{y_1}\ge2$. Start both boxes at $e_{x_1}+e_{y_1}$ with steps
\[
  e_{x_2}-e_{x_1},\quad e_{y_2}-e_{y_1},\quad e_{x_1},\quad e_{y_1}.
\]
The cost in each pair is $(2,1)$.

\st{Exactly one zero slope} Use Lemma~\ref{strip} with $b_1,b_2>0$ and $H_{x_1}\ge2$. Start both boxes at $e_{x_1}$ with steps
\[
  e_{x_2}-e_{x_1},\quad e_{x_1}+e_r,\quad e_r,\quad e_{y_1},
\]
of cost $(2,1)$ in $(x_1,x_2)$ and $(1,2)$ in $(y_1,r)$ (permitted by $H_r\ge3$). For $X=1$, and for $X=2,r=1$, Lemma~\ref{strip} suffices. For $X=r=2$, put all $X$ on either $x_i$: in $\{x_{3-i}=0\}$, releasing $x_i$ at $(x_1,x_2,y_1,r)=(0,0,0,A)$ stays in $\{y_1=0,U=0\}$ and reaches $r=A+b_i$, while the upper far vertex from Lemma~\ref{strip} supplies the $x_i$-axis length $B$ and next bound $x_i\le B+dr$ along $U=0$; thus both two-faces $y_1=0$ and $U=0$ satisfy Lemma~\ref{polysq} in $(x_i,r)$ and contain $(2,2)$, with upper value $y_1=A+2b_i-2\ge1$. Interpolating the two endpoints and the two choices of $i$ covers all corners.

\st{Two zero slopes} Use \eqref{double} and Lemma~\ref{fourpoly}; Lemma~\ref{strip} gives $H_s\ge3$ and $H_r\ge3$.
\begin{itemize}
\item If $c\ge2$ (interchanging groups if needed), start both boxes at $0$ with steps $e_u,e_v,e_s+e_r,e_s+2e_r$, of cost $(2,1,3,1)$ in $(s,u,r,v)$. The projections $(0,0),(1,1),(1,2)$ lie in the strips, and $(2,3)$ lies in all four polygons by $r\ge A+2c-1\ge4$ at $s=2$ and $[1,2]^2$, with both capacities in \eqref{rect} at least $1$.
\item If $c=d=1$, no side can have $A=B=1$, since $U+V+u+v=2$ contradicts Proposition~\ref{narrow}(1). Thus take $A_P\ge2,B_P=1$ and $A_Q=1,B_Q\ge2$. Use steps $e_u,e_v,e_r,e_s+e_r$ starting at $0$ on $P$ and at $e_s$ on $Q$, of cost $(2,1,2,1)$ in $(s,u,r,v)$. The projected points are $(0,0),(0,1),(1,1),(1,2)$ on $P$ and $(1,0),(1,1),(2,1),(2,2)$ on $Q$, all covered by the strips and $[1,2]^2$ with both capacities in \eqref{rect} at least $1$.
\end{itemize}
Every basis above is unimodular by its $2\times2$ block structure.
\end{proof}

\section{One marked triangle: receiver and capacity lemmas}\label{rule}
Fix a marked triangle $F$ outside marked tetrahedra, with containing slacks $x,t$ and edge masses
\[
  y_0+y_1+y_2=a_L+bx+ct,\qquad b,c\in\Z_{\ge0},\quad b+c>0.
\]
Keeping only mass $j$ gives the pure polygon $D_j$ of label $j$. Call a label \emph{shared} if its vertex lies on a second marked triangle, and \emph{ordinary} otherwise. At an ordinary label, $D_j$ contains $[0,1]^2$ by Lemma~\ref{smallcorner}. At a shared label $j$, $D_j$ is a complementary unit triangle on a witnessing side, with opposite slack
\begin{equation}\label{shared}
  W=B_L-x-t+d_i y_i+d_k y_k,\qquad \{j,i,k\}=\{0,1,2\}.
\end{equation}
If $d_k=0$, Lemma~\ref{strip} on $y_i=0$ shows that $k$ is also shared with the same $W$; in particular, at any shared label the coefficient toward an ordinary label is positive.

Call a facet of the form $x+t\le2+\gamma y_s$ ($\gamma>0$) a \emph{diagonal specifying $s$}. A bound $x+t\le2$ with primitive slack $2-x-t$ is excluded by Proposition~\ref{narrow}(1). We first record two structural lemmas reused across Sections~\ref{positive} and~\ref{zero}.

\begin{lem}[Small-maximum prism]\label{smallmax}
Suppose $b>0$ and $\max_{t=0}x=1$ on some side. Then on both sides the far facet of $\{t=0\}$ gives $x\le D_L+pt$ with $p\ge1$, and full mass triangles occur for all $0\le x\le D_L+pt$ at $t\in\{0,1\}$. Consequently $H_t\ge3$, and no collapse (Section~\ref{collapse-sec}) can occur in the $t$-direction.
\end{lem}
\begin{proof}
At $t=0$ the unit-width side has full end triangles at $x=0,1$, so Lemma~\ref{bundle} gives the common far facet $x\le D_L+pt$ on both sides, with $p\ge1$ by ambient width. Lifting the two end triangles to $t=1$ and taking convex hulls gives full mass triangles throughout $0\le x\le D_L+pt$ for $t\in\{0,1\}$. Hence $H_t\le2$ splits via $t\in\{0,1\}$, then $x$, then masses. If a collapse occurred in the $t$-direction, its pure edge at $t=1$ would end at $(x,t)=(1,1)$, contradicting the full pure interval $[0,D_L+p]\times\{1\}$ of length $D_L+p\ge2$.
\end{proof}

\subsection{Transfers from shared labels}
\begin{lem}\label{transfer}
Suppose $b,c\ge1$ and $l$ is ordinary. At a shared label $j$ with third label $k$, one unit on $l$ suffices through total height $x+t\le2$. At $(x,t)=(2,1)$, three units on $l$ suffice unless a diagonal specifies $k$; with one unit on $k$ as well, two units on $l$ suffice if $d_k>0$, and three always suffice.
\end{lem}
\begin{proof}
Lifting the pure triangle at $j$ along $y_l$ covers totals through $B_L+d_l$, leaving only $B_L=d_l=1$. Put $X=x+t$. We claim that $X$ reaches $3$ on $\{y_k=0\}$ unless a diagonal specifies $k$, and always reaches $3$ on the whole polytope.

If $\max_{\{y_k=0\}}X=2$, the polygon $W=y_k=0$ ends at the segment $y_l=1,X=2$. Its upper facet has slack $g=1-y_l+qW+hy_k$ with $q,h\in\Z$ (the returning edge from $(2,0,1,0)$ to $(1,0,0,0)$ fixes $t,W,y_k$, and the edge $X=2$ varies $t$ fixing $y_l,W,y_k$). Testing the pure $l$-point at $(1,0)$ (where $W=y_l=a_L+b\ge2$) gives $1+(q-1)y_l\ge0$, so $q\ge1$; releasing $W$ at $(2,0,1,0)$ gives $X=1+q$, so $q=1$. Substituting $W$ yields $g=2-X+(d_k+h)y_k$. Testing $(1+d_k,0,0,1)$ (if $d_k>0$) or the Lemma~\ref{strip} point $(2,0,1,1)$ (if $d_k=0$, where $a_L-1+2b\ge2$) shows $d_k+h\ge0$, and $d_k+h=0$ is excluded by Proposition~\ref{narrow}(1). Thus $g=0$ is a diagonal specifying $k$, and releasing $y_k$ reaches $X=3$, proving the claim.

Now apply Lemma~\ref{multi} ($p=2,m=1$) to capacities $(3,0)$, $(3,1)$, or $(2,1)$ (when $d_k>0$); each budget is at least $3$, so the $B=2$ terminal-facet check is not needed.
\end{proof}

\subsection{Primary facets at ordinary labels}
Consider a growing direction $b>0$ such that $\max_{t=0}x\ge2$ on both sides (automatic when any label is shared, by releasing an ordinary label at the shared pure $x$-endpoint in \eqref{shared}). When $c=0$, we apply the following ordinary calculations only when all three labels are ordinary.

At an ordinary label $j$, the facet at its pure $x$-endpoint (the \emph{primary facet}) has the form
\[
  x\le A_j+p_j t+\sum_{i\ne j}\beta_i^j y_i.
\]
By Lemma~\ref{lift}, the pure interval at $t\in\{0,1\}$ ends at $A_j+p_j t$. An endpoint equal to $1$ is called a \emph{stop}. At a stop, every $\beta_i^j\ge0$: test each other label $i$ at that level (using a transfer $i\to j$ if $i$ is shared at $t=1$, which keeps $y_i=a_L+b+c-1\ge2>0$). Both $\beta_i^j$ cannot vanish: at $t=0$ this contradicts $\max_{t=0}x\ge2$; at $t=1$ it gives $x+(A_j-1)t\le A_j$, where ambient widths $\ge2$ force $A_j=2$, excluded by Proposition~\ref{narrow}(1).

At a level-$0$ stop, releasing a positive receiver $y_i$ gives a transfer at cost $1/\beta_i^j\le1$. At a level-$1$ stop, the same holds whenever the $y_i$-releasing edge on $t=0$ from the pure $x$-endpoint $w$ lifts to a nondegenerate segment at $t=1$: its primitive direction is $(\beta_i^j,0,1,0)$ and its lifted length is a positive integer, giving $x=2$ at $y_i=1/\beta_i^j\le1$. A \emph{collapse} means the two endpoints of that releasing edge lift to the same point.

\subsection{Geometry and exact capacity of a collapse}\label{collapse-sec}
At a collapse, the lifted point $r_0=(1,1)$ is the intersection of two distinct lifted edges, hence a vertex of the polytope and of the pure polygon $D_j$. Both pure axes of $D_j$ cannot reach $2$, by the segment joining $(2,0)$ and $(0,2)$.

Suppose the pure $t$-axis of $D_j$ has length $1$. The next primitive step at $(0,1)$ is $(1,p)$ with $p\ge0$ by the supporting line; $p>0$ would place $(1,1)$ strictly inside $[(1,0),(1,1+p)]$, so $p=0$ and $[(0,1),r_0]$ is a horizontal edge. At $r_0$, the collapsed triangle supplies two descending edges, so the fourth edge must ascend (otherwise $t\le1$ globally). In the mass facet $y_k=0$ spanned by the two descents and the horizontal edge, the tangent cone makes $[(0,1),r_0]$ the entire maximum face of $t$. Hence at $(0,1)$ the two other edges of $y_k=0$ descend to $t=0$, spanning a unit triangle by Lemma~\ref{descent}; one is the pure $t$-axis, giving a second mark at the ordinary label $j$, a contradiction.

Thus the pure $x$-axis has length $1$ ($A_j=1$), and $A_j+p_j=1$ immediately gives $p_j=0$, so the edge from $w=(1,0)$ to $r_0=(1,1)$ is vertical. Write the primary slack as
\begin{equation}\label{vertical}
  X=1-x+\beta_i y_i+\beta_k y_k.
\end{equation}
Let $I$ be the set of receivers collapsing at $w$ on this side. By Lemma~\ref{descent}, their edges and the vertical edge span a unit simplex in $X=0$ with opposite slack
\begin{equation}\label{secondary}
  T=1-t-\sum_{r\in I}y_r+qX+\sum_{r\notin I}h_r y_r.
\end{equation}
Since the pure $t$-axis reaches $2$, the outgoing pure step $(-1,q)$ has $q\ge1$. Also $\beta_u\ge1$ for all $u\in I$ (since $\beta_u=0$ puts $y_u=a_L+b\ge2$ on $X=t=0$, precluding collapse) and $h_u\ge0$ for all $u\notin I$ (if $\beta_u=0$, the same pure $(1,0)$ point gives $1+h_u(a_L+b)\ge0$; if $\beta_u>0$, a negative $h_u$ would produce a primitive descent from $r_0$ to $t=0$ releasing $y_u$, forming another collapsed triangle). Two different collapses across $P$ and $Q$ span the common three-face $X=0$, forcing $X=0$ to be a marked tetrahedron (Section~\ref{incidences}), which is unit on any side witnessing a collapse so both receivers collapse there.

\begin{lem}[Capacity at a collapsed stop]\label{collapse-cap}
Extend $h_r$ by $0$ on $I$ and set $\eta_r=q\beta_r-\one_{r\in I}+h_r$. Then $\eta_r\in\Z_{\ge0}$ for each nonstarting label $r$. For nonnegative integral capacities $C_r$, a real transfer at $(x,t)=(2,1)$ with $y_r\le C_r$ exists if and only if
\[
  \sum_r \beta_r C_r\ge1 \qquad\text{and}\qquad \sum_r \eta_r C_r\ge q.
\]
\end{lem}
\begin{proof}
Since $\beta_r\ge1$ on $I$, $q\ge1$, and $h_r\ge0$, every $\eta_r\ge0$. Necessity follows from $X,T\ge0$ at $(x,t)=(2,1)$. For sufficiency, an available noncollapsed receiver with $\beta_r>0$ uses its lifted edge, and an available collapsed receiver with $\beta_r\ge2$ uses \eqref{fee} at cost $\le1$. Otherwise every available positive $\beta_r$ equals $1$ and lies in $I$. Put $C_{\mathrm{col}}=\sum_{r\in I,\beta_r=1}C_r$ and $C_{\mathrm{ext}}=\sum_{r\notin I}h_r C_r$; the hypotheses read $C_{\mathrm{col}}\ge1$ and $(q-1)C_{\mathrm{col}}+C_{\mathrm{ext}}\ge q$.
\begin{itemize}
\item If $C_{\mathrm{ext}}>0$, pick available $k\notin I$ with $h_k>0$ and $i\in I$ with $\beta_i=1$. Lifting the unit simplex along $y_k$ and interpolating on $t=1,X=0$ yields $y_i=1,y_k=1/h_k\le1$, with $x=2$.
\item If $C_{\mathrm{ext}}=0$, then $q\ge2$ and $C_{\mathrm{col}}\ge2$. Lifting the unit simplex to $X=1$ gives the full simplex of mass $q$ on $I$ at $t=1$. Interpolating with $r_0$ to $X=1/(q-1)$ allocates $q/(q-1)\le2\le C_{\mathrm{col}}$ units among the unit-coefficient labels in $I$ within their capacities, giving $x=1+q/(q-1)-1/(q-1)=2$.
\end{itemize}
All constructed points lie in the polytope by convexity, so the starting mass is nonnegative.
\end{proof}

Thus cost $1$ suffices when $\beta_i\ge2$, cost $2$ suffices when $\beta_i=1,q\ge2$, and two unit-coefficient collapsed receivers supply $1$ each (handled at the starting label in Section~\ref{extras}). When $q=\beta_i=1$, substitution gives
\begin{equation}\label{diagonal}
  T=2-x-t+\gamma y_k,\qquad
  \gamma=\begin{cases}\beta_k+h_k & |I|=1,\\ \beta_k-1 & |I|=2.\end{cases}
\end{equation}
Here $\gamma>0$ by Proposition~\ref{narrow}(1). When $|I|=2$, $k$ costs $1$ on either side requiring a transfer (by $\beta_k\ge2$, or by the $(t,y_k)$-square on a longer tetrahedron $m_Q\Delta_3$ when $m_Q\ge2$). When $|I|=1$ with $\beta_i=1,\beta_k=0,h_k>0$, the $C_{\mathrm{ext}}>0$ case of Lemma~\ref{collapse-cap} supplies the joint transfer.

Consequently, an integral mass vector supported on ordinary labels at $(2,1)$ belongs to the section if and only if the primary and secondary bounds hold at all supported stops (by Lemma~\ref{pay}).

\subsection{Matching receivers across both sides}\label{match}
Call a primary facet a \emph{singleton} if it has exactly one positive mass coefficient at a stop; separate out the diagonals (including secondary bounds \eqref{diagonal} and those from Lemma~\ref{transfer}).

\begin{lem}[Matching receivers]\label{matchlem}
For a growing direction $b>0$ with $\max_{t=0}x\ge2$ on both sides:
\begin{enumerate}
\item Every nondiagonal singleton is primary at both omitted labels, which are ordinary. Its receiver is therefore unique across both sides; if any label is shared, it must be the unique shared label and the receiver.
\item At a fixed ordinary label $l$, all diagonals specifying a label other than $l$ specify the same label $s$.
\item If a diagonal specifies $s\ne l$, then any primary at $l$ with two positive coefficients can use $s$ at cost $1$ at every stop; if a nondiagonal singleton at $l$ specifies $i\ne s$, it has the form $x\le1+y_i$ at a collapse on the side witnessing the diagonal.
\end{enumerate}
\end{lem}
\begin{proof}
\emph{(1)} At a level-$0$ stop, a singleton omitting a shared label would have zero coefficient toward the ordinary label, contrary to \eqref{shared}. At a level-$1$ stop write the bound as $x\le A+pt+\beta_i y_i$ ($A+p=1$). If the other omitted label is shared, its pure triangle either has length $\ge2$ (so tightness at $(1,1)$ forces its diagonal) or is unit (releasing the ordinary mass at $(1,0),(0,1)$ gives $(2,0),(0,2)$ at $y_i=0$, forcing $A\ge2$ and $A+2p\ge0$, hence $A=2,p=-1$, again a diagonal). Note that $p=-1$ cannot occur at level $0$ (where $A=1$ and the pure square requires $A+p\ge1$), so nondiagonal vs.\ diagonal is common to both sides.

Thus the other omitted label $k$ is ordinary. At level $0$ ($A=1$), $x\le1$ is immediately tight at the pure $x$-endpoint $(1,0)$ of $k$, so the facet is primary at $k$. At level $1$, the bound is tight at $(1,1)\in D_k$, cutting out an edge of $D_k$ by simplicity. Here $A=2$ is a diagonal; if $A=1$, $x\le1$ is also tight at $(1,0)$; if $A\ge3$, the edge cannot reach $t\ge2$ (as $p=1-A$ would force $x<0$), so it reaches $(A,0)$. In all nondiagonal cases the facet is primary at $k$ as well, on both sides. Two distinct singleton receivers would share an omitted ordinary label, contradicting uniqueness of its primary facet.

\emph{(2)--(3)} A diagonal omitting $l$ cuts the unique pure edge of normal $(1,1)$ on $D_l$ by simplicity, fixing its ambient facet and receiver $s$ in the common fan. Its pure $x$-intercept is $1$ or $2$. If $2$, the diagonal is primary on both sides with pure bound $x+t\le B_L$ ($B_L\ge2$); the only stop is at level $1$ when $B_L=2$, which cannot collapse (since collapse forces $x$-length $1$), so $s$ costs $1$.

If the intercept is $1$, the pure square and diagonal force the vertical edge to $(1,1)$ on both sides. For any receiver $r\ne s$ with $\beta_r>0$, releasing $r$ at the witnessing endpoint gives $(1+\beta_r,0,0)$, so the diagonal forces $\beta_r=1$; in $X=y_s=0$ it gives $t+y_r\le1$ with all three unit corners present, so $r$ collapses. If $r$ is the sole receiver, the primary is $x\le1+y_r$. Otherwise $s$ costs $1$ unless $s$ also collapses on some side; in that case $X=y_r=0$ is triangular on the witnessing side too, shares the vertical unit edge, and is therefore unit. At $(1,1)$ the diagonal is tight and uniquely released by the downward edge, so the edge to $(t=0,y_s=1)$ stays on the diagonal, giving $\beta_s=1+\gamma\ge2$, again cost $1$.
\end{proof}

\begin{cor}[Plain-basis ordinary check]\label{plaincor}
Under the hypotheses of Lemma~\ref{matchlem}, fix an ordinary starting label $l$ having no starting unit-coefficient double contraction on either side, and assume no collapsed nondiagonal singleton $x\le1+y_r$ ($r\ne l$) occurs on either side. Choose $s\ne l$ prescribed by any diagonal omitting $l$ or nondiagonal singleton specifying a receiver $\ne l$, or otherwise any common cost-$1$ receiver at $l$ if needed. Then $s$ is well defined, costs $1$ at $l$, and for every ordinary label $j\in\{l,s,m\}$:
\begin{enumerate}
\item at $(2,0)$, $y_l,y_s\ge1$ suffices;
\item at $(2,1)$, any integral vector with $y_s=1$, $y_m\in\{0,1\}$, and $y_l\ge3-y_m$ satisfies the transfer test at every supported ordinary label.
\end{enumerate}
\end{cor}
\begin{proof}
Well-definedness and cost $1$ at $l$ follow directly from Lemma~\ref{matchlem} (at most one releasing edge at $l$ collapses outside the tetrahedron case, where cost $1$ was verified in Section~\ref{collapse-sec}). At $(2,0)$, a level-$0$ stop at $s$ cannot have $\beta_l^s=0$ (its primary would be a level-$0$ nondiagonal singleton specifying $m\ne l$, contradicting the choice of $s$), and a stop at $m$ uses $l$ or $s$. At $(2,1)$, $l$ uses $s$; any other ordinary stop with two positive coefficients uses $l$ at cost $\le2$ (available since $y_l\ge2$) or uses $s$ (if a diagonal specifies $s$), and when $y_m=1$ uses a noncollapsed receiver or the joint tetrahedral transfer; a singleton specifying $s$ costs $1$ (as collapsed singletons $x\le1+y_s$ are excluded); and a singleton specifying $l$ has $y_l\ge2$ (plus $y_s=1$ for its joint transfer if a secondary diagonal omitting $l$ occurs, which must specify $s$ by choice of $s$).
\end{proof}

Note that the threshold $y_l\ge3-y_m$ in Corollary~\ref{plaincor}(2) holds automatically in the two-positive-slope case (Section~\ref{positive}), whereas in the zero-slope case (Section~\ref{zero-grow}) we only have $y_l\ge2-y_m$ and therefore handle the no-collapsed-singleton regime directly once collapsed singletons specifying $l$ are also excluded.

\section{One marked triangle: two positive slopes}\label{positive}
Assume $b,c>0$ and fix an ordinary starting label $l$. By Lemma~\ref{depth}, choose the notation so that $H_x\ge3$.

\subsection{Choosing a nonshort direction}
\begin{lem}[Direction reduction]\label{dirred}
Either $z\in P_M+Q_M$, or $l$ admits a box, or after possibly exchanging $x$ and $t$ we have $H_x\ge3$, $\max_{t=0}x\ge2$ on both sides, and $x$ is not \emph{short} (meaning no collapse occurs with singleton primary $x\le1+y_i$ and $H_i=1$).
\end{lem}
\begin{proof}
If $\max_{t=0}x=1$ on some side, Lemma~\ref{smallmax} gives $H_t\ge3$; exchange $x$ and $t$. If the new direction also has maximum $1$, then $H_x,H_t\ge3$ and every pure polygon satisfies Lemma~\ref{polysq} and contains $[1,2]^2$, so the basis $e_x,e_t,f_m,e_x+e_t+f_s$ from $0$ (cost $(2,2,1,1)$) gives a box. Thus assume $\max_{t=0}x\ge2$ on both sides.

Suppose $x$ is short, with singleton primary $x\le A_L+y_i$ ($A_P=1,H_i=1$), common to the two ordinary labels other than $i$ by Lemma~\ref{matchlem}(1). Interior slack gives $H_x\le A_P+A_Q$. If $H_t\le2$, assign $(x,t,y_i)=(1,1,1)$ to $P$ and $(H_x-1,H_t-1,0)$ to $Q$: on $P$ the remaining mass $\ge2$ distributes freely between the two ordinary labels (via pure squares and Lemma~\ref{transfer}), while on $Q$ both ordinary axes reach $A_Q$ at $t=0,1$, splitting $z$.

If $H_t\ge3$, exchange $x$ and $t$. The new direction reaches $2$ on $x=0$ on the witnessing side (since collapse forces pure $t$-length $\ge2$), and cannot have maximum $1$ on the partner by Lemma~\ref{smallmax}. Hence exchanging cannot loop.

If $t$ is also short, with bound $t\le C_L+y_k$ ($H_k=1,H_t\le C_P+C_Q$), then $k\ne i$: at the witnessing label of the $x$-collapse the outgoing pure edge from $(1,1)$ goes in direction $(-1,q)$ ($q\ge1$), inconsistent with a horizontal edge from $(0,C_P)$ to $(1,C_P)$ when pure $t$-length $\ge2$. By Lemma~\ref{matchlem}(1), every label is ordinary. Let $j$ be the third label; its pure polygon lies in $[0,A_L]\times[0,C_L]$, and on $P$ the step from $(0,C_P)$ reaches $(1,C_P)$, making $D_j$ the full rectangle $[0,A_L]\times[0,C_L]$ on both sides by the common fan. Releasing $y_i$ at all four vertices of this rectangle preserves both $t$-bounds and $x=0$ while raising the upper $x$-bound by $1$, generating $[0,A_L+1]\times[0,C_L]$ at $y_i=1,y_k=0$ (and symmetrically $[0,A_L]\times[0,C_L+1]$ at $y_i=0,y_k=1$). Splitting $(H_x,H_t)$ integrally within $[0,A_P]\times[0,C_P]$ and $[0,A_Q]\times[0,C_Q]$ and placing $y_i=1$ on one side and $y_k=1$ on the other decomposes $z$.
\end{proof}

\subsection{The two bases}
Reduce by Lemma~\ref{dirred} to a nonshort direction with $H_x\ge3$ and $\max_{t=0}x\ge2$ on both sides.

\st{Shifted basis (avoiding $(2,1)$)} First suppose a nondiagonal singleton specifies $i\ne l$ with $H_i\ge2$. Start both boxes at $e_x$ with steps
\begin{equation}\label{shifted}
  e_t-e_x,\qquad e_x+f_i,\qquad f_i,\qquad f_m,
\end{equation}
where $m$ is the other ordinary label. The cost is $(2,1,2,1)$ in $(x,t,y_i,y_m)$. At $x+t=1$ the mass total is at least $2$ and the section is full. At $(2,0)$ and $(1,1)$ we have $y_i\in\{1,2\}$ and $y_l+y_m\ge1$: both ordinary labels can use $i$; if $i$ is shared its coefficients toward $l,m$ are positive; if $i$ is ordinary its pure square is present and it has both coefficients positive at any level-$0$ stop by uniqueness of the singleton.

\st{Plain basis} Otherwise, setting aside a starting unit-coefficient double contraction for Proposition~\ref{extras-prop} below, every collapsed nondiagonal singleton $x\le1+y_r$ ($r\ne l$) is excluded (by nonshortness if $H_r=1$ and \eqref{shifted} if $H_r\ge2$). Choose $s\ne l$ as in Corollary~\ref{plaincor}, write $m$ for the third label, and start both boxes at $0$ with
\begin{equation}\label{plain}
  e_x,\qquad e_x+f_s,\qquad f_m,\qquad e_t,
\end{equation}
of cost $(2,1,1,1)$ in $(x,t,y_s,y_m)$. For $x,t\le1$, $y_l\ge1$ at $(1,1)$, so pure squares and Lemma~\ref{transfer} suffice. At $(2,0)$ and $(2,1)$ we have $y_s=1$, $y_m\in\{0,1\}$, and $y_l\ge3-y_m$ at $(2,1)$. Corollary~\ref{plaincor} verifies all ordinary labels. At a shared label: if the other nonstarting mass vanishes, $y_l\ge3$ and no diagonal specifies that absent label (else it would have been chosen as $s$), so Lemma~\ref{transfer} applies; if both nonstarting masses are present, Lemma~\ref{transfer} applies unless $y_l=2$, $B_L=d_l=1$, and the coefficient toward the other nonstarting label is $0$---in which case $y_l=2$ forces $a_L=b=c=1$ and $W+y_j+y_k=2$, contrary to Proposition~\ref{narrow}(1).

\subsection{A unified box next to a unit tetrahedron}\label{extras}
\begin{prop}[Box next to a double contraction]\label{extras-prop}
Suppose $H_x\ge3$, $b\ge1$, $c\ge0$ (with all labels ordinary if $c=0$), and the ordinary starting label $l$ has a unit-coefficient double contraction on $P$. Then $l$ admits a box.
\end{prop}
\begin{proof}
Write the primary and secondary slacks at $l$ as
\[
  X=D_L-x+y_i+y_k,\qquad S=m_L-t-y_i-y_k+qX,\qquad D_P=m_P=1,\quad q\ge2.
\]
At the marked tetrahedron $X=0$, the facet $x=0$ gives $X\le D_L+y_i+y_k$ with a two-label group stopping at $1$ on $P$, so $H_i+H_k\ge3$ by \eqref{outside}. Relabel so that $H_i\ge2$. Start both boxes at $f_i$ with steps
\begin{equation}\label{tetbox}
  e_t,\qquad e_x,\qquad e_x+f_i,\qquad f_k-f_i,
\end{equation}
which is unimodular of cost $(2,1,2,1)$ in $(x,t,y_i,y_k)$. We check all $16$ corners on either side $L\in\{P,Q\}$ (with arbitrary $D_L\ge1,m_L\ge1$):
\begin{itemize}
\item $x=0,t\in\{0,1\}$: corners $(0,t,1,0)$ and $(0,t,0,1)$ have $y_i+y_k=1\le a_L+ct$, lying in the full sections at $(0,0)$ and $(0,1)$.
\item $x=1,t\in\{0,1\}$: corners have $(y_i,y_k)\in\{(1,0),(0,1),(2,0),(1,1)\}$, so $y_i+y_k\le2\le a_L+b$. At $t=0$ the first $x$-lift of $F$ is full. At $t=1$, if $c=0$ all labels are ordinary and pure squares give the full section; if $c>0$ then $y_l=a_L+b+c-(y_i+y_k)\ge1$, so pure squares and Lemma~\ref{transfer} give the section via Lemma~\ref{pay}.
\item $x=2,t\in\{0,1\}$: the four corners have $(y_i,y_k)\in\{(2,0),(1,1)\}$, so $y_i+y_k=2$ and $t+y_i+y_k\le3\le m_L+q$. By Corollary~\ref{liftsimplex} applied to the tetrahedral facet $X=0$ of $L$, the full simplex $t+y_i+y_k\le m_L+q$ occurs at $X=1$. Each such point lies in $L$ with $x=D_L+y_i+y_k-X=D_L+1\ge2$. Interpolating with $(1,t,y_i,y_k)\in L$ (or taking equality when $D_L=1$) places $(2,t,y_i,y_k)$ in $L$.
\end{itemize}
This verifies all corners simultaneously for all $D_L\ge1$.
\end{proof}

\section{One marked triangle: one zero slope}\label{zero}
Assume $b=0$ and $c>0$, and fix an ordinary starting label $l$. Write the remaining labels $j,k$. By Lemma~\ref{incline} applied to $t=0$, we have $H_t\ge3$ and, for $t\in\{0,1\}$,
\begin{equation}\label{stripineq}
  0\le x\le B_L+pt+\sum_r d_r y_r,\qquad \sum_r y_r=a_L+ct,\quad y_r\ge0.
\end{equation}

\subsection{One shared label}
Suppose $j$ is shared (so $W=B_L-x-t+d_l y_l+d_k y_k$ with $p=-1,d_j=0,d_l>0$) and $d_k>0$. Then $k$ is ordinary since its pure $x$-edge has length $B_L+d_k a_L\ge2$ on both sides. In both ordinary pure polygons the slice at $t=1$ reaches $x\ge2$. By Lemma~\ref{lift}, the upper $t$-endpoints at $x=0,1$ are $D,D+p'$; if $D+p'=1$, testing $(0,1),(2,1)$ forces $D=1,p'=0$, so the top horizontal edge at $t=1$ has length $\ge2$, precluding collapse at $x=1$. Thus every positive coefficient costs at most $1$ at any stop, and coefficients are nonnegative (testing the full triangle at $x=0,t=1$) and cannot both vanish (since $j$ reaches $t=2$ purely or by releasing ordinary mass). Any singleton must specify $j$: otherwise on the pure $j$-axis its bound would be tight at the first step and coincide with $W$, whose coefficient toward the originating ordinary label is positive.

Use \eqref{plain} with $x,t$ exchanged (choosing $s=j$ for a singleton, and otherwise any common cost-$1$ receiver at $l$). At $x=t=1$, $y_l+y_k\ge1$ suffices in \eqref{stripineq}. At $t=2$, both $l,s$ have at least $1$ unit, settling both ordinary stops and $j$ at $x=0$. At $(x,t)=(1,2)$ for $j$: if $B_L+d_l\ge3$, lifting the pure triangle of $j$ by $y_l=1$ and interpolating with the base suffices. Otherwise $B_L=d_l=1$: if $y_l\ge2$ the budget in Lemma~\ref{multi} is at least $2$; if $y_l=1$ then $a_L=c=1$ and $y_k=1$, again giving budget $\ge2$. By \eqref{stripineq}, the pure $l$-point at $t=1,x=d_l(a_L+c)$ satisfies $W=0$, $y_k=0$, and $x+t=a_L+c+1\ge3$, verifying both height conditions of Lemma~\ref{multi} even when $B=2$.

\subsection{Two shared labels}
Suppose $j$ is shared and $d_k=0$, so both $j,k$ are shared. Use the coordinates of \eqref{double} with $s=t,u=x,r=y_l,v=y_k,w=U=y_j$, $A=a,d=d_l$, so $v+w=A+cs-r$ and $H_s,H_r\ge3$ by Lemma~\ref{strip}.

First try the basis from $0$ on both sides:
\begin{equation}\label{singlezero}
  e_u,\qquad e_s,\qquad e_s+f_v,\qquad f_w,
\end{equation}
of cost $(2,1,1,1)$ in $(s,u,v,w)$. At $s=0,1$, \eqref{stripineq} verifies containment except possibly at $s=u=v=w=1$ when $A=B=c=1$ (since $r\ge A+c-2$ and $B+dr\ge2$ suffices). At $s=2$ we have $r\in\{A+2c-2,A+2c-1\}$; all four polygons of Lemma~\ref{fourpoly} contain $(2,1),(2,2)$ and reach the upper endpoint, so \eqref{rect} works whenever $B+dr\ge3$, whose failure forces $A=B=c=d=1$, already excluded by Proposition~\ref{narrow}(1).

Now assume $A_P=B_P=c=1$, hence $d\ge2$. By Lemma~\ref{polysq}, at $r=2$ all four polygons contain $2\le s\le4$; thus at $s=3,r=2$, both $u\in\{0,1\}$ and both extremes $v=0$ and $w=0$ occur on both sides.

\st{Two placements} Try $e_u,e_s,e_s+f_v,e_s+f_w$ from $0$ on both sides (cost $(3,1,1,1)$ in $(s,u,v,w)$). At $s=1,2$ the checks above apply; at $s=3$ we need $v=w=1$, i.e., $r=A+1$. This holds on $P$ ($r=2$). On $Q$ it suffices to reach both extremes $v=0$ and $w=0$ at $r=A_Q+1,s=3$ for $u\in\{0,1\}$, then average. Suppose one extreme fails, say $w=0$ (forcing $A_Q\ge2$, so \eqref{singlezero} works from $0$ on $Q$). We show that $P$ accepts \eqref{singlezero} translated by $e_s$, again at cost $(3,1,1,1)$.

\st{What failure forces} On $w=0$, write the terminal slack of the pure $s$-axis as
\[
  T=D+p u+\beta v-s.
\]
By Lemma~\ref{lift}, the pure interval at $u\in\{0,1\}$ ends at $D+pu$. Testing $s=1,v=0,u=4$ (feasible by \eqref{stripineq} since $B+d(A+1)\ge5$) gives $D+4p\ge1$. On $Q$ at the failing $u$, put $E=D+pu$. Reaching $s=3$ with $v\le2$ would suffice by interpolation with $r=2$, so $E\le2$. Hence $1\le D+4p=E+(4-u)p\le2+(4-u)p$ with $4-u\in\{3,4\}$, forcing $p\ge0$ and $D\le E\le2$. Testing $s=4,r=2,u=0$ forces $\beta\ge1$.

If $E=2$, release $v$ on $T=0$ and lift to $u$: a noncollapsed edge gains $1$ at $v\le1$, while a collapse gives a unit triangle $u+v\le1+q'T$ with $q'>0$ (from $s=u=r=1$) and $q'\beta\ge2$ (otherwise $s\le D+1$ at $u=0$), so \eqref{fee} gains $1$ at $v\le2$, impossible.

Hence $E=D=1$. When $u=1$ this gives $p=0$ and the pure $u$-edge on $T=0$ has length $\ge4$, precluding collapse; thus $\beta=1$ (else one step suffices). On $T=0$ the upper $v$-endpoint at $u\in\{0,1\}$ is $K+hu$, giving ambient bound $v\le K+hu+qT$ in $w=0$. If $D_P=1$, then on $P$ at $u=0$ we have $T=2-r$; at $r=2$ the endpoint $s=1+K_P\ge B_P+2d-1$, while releasing $T$ there gives $s=K_P+q\le B_P+d$ at $r=1$, forcing $q\le2-d\le0$. On $Q$, testing $r=1,s=B_Q+d-u$ then gives $K_Q+hu\ge v=A_Q+B_Q+d-u-1\ge2$, making $v=2$ available on $T=0$, a contradiction.

\st{Translation on $P$} Thus $D_P\ge2$. On $P$, \eqref{singlezero} shifted by $e_s$ uses at most one mass at $s=1$, and $r\in\{1,2,3\}$ at $s=2$ (covered by strips, $[1,2]^2$, and pure intervals). At $s=3$, $v=w=1$ gives $r=2$ (available); for $v=1,w=0$ interpolate from the pure endpoint if $D_P+pu\ge3$, or if $D_P+pu=2$ release $v$ on $T=0$ using $\beta=1$. At $u=1$, $D_P+p=2$ forces $p=0,D_P=2$; on the pure polygon $v=w=0$ of $P$, the upper $u$-endpoint is $B_P+dA_P+(d-1)s$ on $s\in[0,1]$, so Lemma~\ref{turn} at $s=2$ gives length at least $3d-2\ge4$ in $T=0$, precluding collapse.

\subsection{No shared label: small maximum in $t$}
Assume now that all three labels are ordinary. Normalize \eqref{stripineq} so that $\min_i d_i=0$ and write the far facet slack as
\begin{equation}\label{prism}
  W=B_L+pt-x+\sum_{i=0}^2 d_i y_i,\qquad \min_i d_i=0,\quad B_L\ge1.
\end{equation}
At $t\in\{0,1\}$, nonnegativity of $y_i,x,W$ suffices by Lemma~\ref{incline}; every pure square is present, so $B_L+p\ge1$.

Suppose first that $\max_{x=0}t=1$ on some side. By Lemma~\ref{smallmax} (with $x,t$ exchanged), $t\le C_L+qx$ ($q\ge1$) on both sides and $H_x\ge3$. On each pure polygon $D_j$, the slice at $x=1$ reaches $C_L+q\ge2$, and the other bound is $x\le B_j+p_j t$ ($B_j=B_L+d_j a_L$, $p_j=p+d_j c$). If $B_j+p_j\ge2$, then $(2,1)\in D_j$ and Lemma~\ref{turn} gives $t\ge C_L+2q-1\ge2$ at $x=2$, so $[1,2]^2\subseteq D_j$. If $B_j+p_j=1$, the segment $\{1\}\times[0,2]\subset D_j$ forces $p_j=0,B_j=1$, hence $B_L=1,p=0,d_j=0$ (as $B_L+p\ge1$). Choose $s$ with $d_s>0$ (by width). At $(2,1)$, one unit on $s$ suffices by \eqref{prism}; releasing $y_s$ at $(1,C_L+q)$ along $W=0$ and $t=C_L+qx$ reaches $(2,C_L+2q)$ with $y_s\le1/d_s\le1$, so interpolation gives a transfer from label $j$ to label $s$ at $(2,2)$ using at most one unit. The same $s$ works for every failing label across both sides.

Thus if $s\ne l$ (or if no label fails), $e_x,e_t,f_m,e_x+e_t+f_s$ from $0$ (cost $(2,2,1,1)$) provides a box. For the remaining starting label $l=s$ (when $s$ is unique), let $k,m$ be the other two labels and use
\[
  e_x,\qquad e_x+e_t,\qquad e_t+f_k,\qquad f_m
\]
from $0$ (cost $(2,2,1,1)$). For $y_k=0$, the only corner outside $[0,1]^2$ is $(2,1)$, where $y_s=a_L+c-y_m\ge1$ suffices in \eqref{prism}. For $y_k=1$, $(0,1),(1,1)$ lie in the strip, $(1,2)$ is full (each pure interval at $x=1$ reaches $C_L+q\ge2$), and at $(2,2)$ we have $y_s=a_L+2c-1-y_m\ge1$, supplying the transfers above via Lemma~\ref{pay}.

\subsection{No shared label: stops in the growing direction}\label{zero-grow}
Now assume $\max_{x=0}t\ge2$ on both sides (all three labels ordinary). At any starting unit-coefficient double contraction, Proposition~\ref{extras-prop} (with $x,t$ exchanged) applies; omit that starting case below. We apply Section~\ref{rule} with $t$ growing and $x$ auxiliary, testing $t=2$ at $x\in\{0,1\}$.

At a single collapse with primary $T=1-t+\beta_i y_i+\beta_k y_k$, the primary is vertical in $(t,x)$ and the pure $x$-interval ends at $1$, so the secondary facet \eqref{secondary} is necessarily $W$ in \eqref{prism}:
\begin{equation}\label{zero-sec}
  W=1-x-y_i+qT+hy_k.
\end{equation}
In particular, a collapsed singleton $T=1-t+y_i$ gives $p=-q$, $d_i=q-1$, $d_k=h$, and $d_j=0$ at the originating label $j$ (in general every collapsing label has $d_j=0$, since a zero primary coefficient would give an edge of length $a+c\ge2$ in the full first mass section, which cannot collapse by Lemma~\ref{lift}).

\st{Small target slack at a collapsed singleton} If a collapsed singleton $T=A_L-t+y_i$ ($A_P=1$) has $H_i\le2$, then on $P\cap\{y_i=0\}$ all vertices lie at $t\in\{0,1\}$, where \eqref{prism} gives the full description with strictly positive $x$-intervals (by the pure squares). By common-fan invariance the same combinatorial-cube description persists on $Q\cap\{y_i=0\}$ through $t=A_Q$, with positive edge length $B_Q-qA_Q\ge1$ on $T=y_k=0$. Lifting all vertices of $\{y_i=0\}$ to $y_i=1$ yields the full description \eqref{prism} for $0\le t\le A_L+1$, with smallest upper $x$-capacity $B_L-qA_L-1\ge0$. Splitting $H_i$ into zeros and ones, then $H_t$ within $A_L+y_i$, then the remaining two masses, and finally $H_x$ decomposes $z$.

Thus every collapsed singleton $T=1-t+y_r$ satisfies $H_r\ge3$. Three cases remain:
\begin{enumerate}
\item \emph{No collapsed singleton $T=1-t+y_r$ occurs for any label $r$ (so every singleton can use a single unit on its specified receiver).} Use \eqref{plain} with $x,t$ exchanged, choosing $s\ne l$ prescribed by any diagonal omitting $l$ or nondiagonal singleton specifying a receiver $\ne l$, or otherwise a common cost-$1$ receiver at $l$ when needed (two distinct prescriptions would force a collapsed singleton by Lemma~\ref{matchlem}(3)). At $t=2$, $y_l+y_s+y_m=a_L+2c\ge3$ gives $y_s=1$, $y_m\in\{0,1\}$, and $y_l\ge2-y_m$. At $(t,x)=(2,0)$, both $l,s$ have at least $1$ unit, and a level-$0$ stop at $s$ cannot have $\beta_l^s=0$ (else it would be a nondiagonal singleton specifying $m\ne l$, contradicting the choice of $s$). At $(t,x)=(2,1)$: every singleton uses its single available unit (at $l$ or $s$, since a singleton specifying $m$ would have been chosen as $s$); when $y_m=0$, we have $y_l\ge2$ and $y_s=1$, so any stop at $s$ with two positive coefficients uses $l$ at cost $\le2$ (no secondary diagonal omitting $l,s$ can specify $m$ by the choice of $s$); when $y_m=1$, all three labels have at least $1$ unit, so every stop with two positive coefficients uses a noncollapsed receiver or the joint transfer on a tetrahedron.
\item \emph{A collapsed singleton $T=1-t+y_i$ with $h>0$.} Let $j$ be the witnessing omitted label and $k$ the third label; $T$ is primary at both $j,k$ by Lemma~\ref{matchlem}(1). Use $e_t+f_i,e_t+f_k,f_i,e_x$ from $0$ at $j$ (cost $(2,1,2,1)$ in $(t,x,y_i,y_k)$), and use \eqref{plain} (with $x,t$ exchanged) shearing $k$ at $i$ and shearing $i$ at $k$. At $t\le1$, at most two nonstarting units are used. At $t=2$, every box supplies $y_i\ge1$ and $y_k\ge1$, satisfying $(q-1)y_i+h y_k\ge q$, so Lemma~\ref{collapse-cap} handles $j$. Label $k$ cannot collapse (since $d_k=h>0$), so $y_i\ge1$ suffices. At $i$: if $q=1$, the diagonal $W=2-t-x+hy_k$ specifies $k$, and uniqueness of the singleton $T$ precludes a nondiagonal singleton at $i$ specifying $j$, so Lemma~\ref{matchlem}(3) gives cost $1$ for $k$; if $q>1$, no diagonal can specify a label other than $i$ (at the common omitted label it would force $q=1$ with the same secondary $W$, contradicting $p=-q$), and $d_i=q-1>0$ precludes collapse at $i$, so $k$ costs $1$.
\item \emph{A collapsed singleton $T=1-t+y_i$ with $h=0$ (so $q\ge2$).} As above, no conflicting diagonal exists, and $H_i\ge3$.
  \begin{itemize}
  \item At a starting label $l\ne i$ (with third label $m$): if $a_L+c\ge3$ on both sides, use $e_x,e_t+f_i,e_t+2f_i,f_m$ from $0$ (cost $(2,1,3,1)$ in $(t,x,y_i,y_m)$); at $t=1$ total mass $\ge3$ holds all three units, and at $t=2$ we have $y_i=3$ and $y_l+y_m\ge1$, covering $i$ (both receivers positive by uniqueness) and all stops using $y_i\ge2$. Otherwise the smaller side has $a=c=1$, whose primary constant cannot be $1$ (else $T+y_l+y_m=2$, contrary to Proposition~\ref{narrow}(1)); thus $c=1$, $A_P=1,a_P\ge2$, and $a_Q=1,A_Q\ge2$. Use $e_x,e_t+f_i,f_i,f_m$ from $0$ on $P$ and from $e_t$ on $Q$ (cost $(2,1,2,1)$): $P$ uses only $t\in\{0,1\}$ (holding $y_i+y_m\le2,3$), while at $t=2$ on $Q$ both $l,m$ reach $t=2$ purely ($A_Q\ge2$) and $i$ uses $y_l+y_m=3-y_i\ge1$. (Note that at corners where $y_l=0$, Lemma~\ref{pay} tests only labels of positive mass.)
  \item At $l=i$, use \eqref{plain} (with $x,t$ exchanged) shearing either other label. On any side needing $y_i\ge2$ at $t=2$ we have $a_L+2c\ge4$, leaving $y_i\ge2$; at any stop of $i$ both receiver coefficients are positive and no collapse occurs since $d_i=q-1>0$.
  \end{itemize}
\end{enumerate}

\section{Completion of the proof}\label{end}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose $z\in(P+Q)_M$ has no decomposition; then Section~\ref{reduce} applies. Fix a matched vertex. Under this assumption (any subcase yielding a direct decomposition of $z$ already gives a contradiction): if the vertex lies on no marked triangle, Proposition~\ref{unmarked} provides a box; if it lies on a marked tetrahedron, Sections~\ref{tetra} and~\ref{triple} provide a box regardless of the number of active groups; otherwise, any marked triangles through the vertex are pairwise edge-disjoint (Section~\ref{incidences}), so at most two can meet at the vertex---two complementary marks are settled by Proposition~\ref{common}, and one mark (at an ordinary vertex) is settled by Sections~\ref{rule}--\ref{zero} according to whether one or both slopes are positive.

Table~\ref{tab:boxes} lists every unimodular local box template used in the proof (up to exchanging $x$ and $t$ in \eqref{plain} and \eqref{tetbox}) together with its shifts, determinant, cost, and available target slacks. In every case the placements satisfy \eqref{cost}, so Proposition~\ref{cover} yields $z\in P_M+Q_M$, a contradiction.
\end{proof}

\st{Scope of the covering method in higher dimensions} The following example shows a limitation in dimensions $d\ge5$ of combining full-coset covering (Proposition~\ref{cover}) with the two-level and width-two exclusions used in this proof. For every $d\ge5$, truncating all $d+1$ vertices of $(d-1)\Delta_d$ at lattice distance~$1$ produces the smooth $d$-polytope
\[
  P_d = \Bigl\{x\in\R^d : 0\le x_i\le d-2\;(1\le i\le d),\;\; 1\le \sum_{i=1}^d x_i\le d-1\Bigr\}.
\]
Its vertices are $e_i$, $(d-2)e_i$, and $(d-2)e_i+e_j$ ($i\ne j$). Every nonzero $u\in\Z^d$ has width at least $d-2\ge3$ on $P_d$: if $u$ has entries of both signs, compare $(d-2)e_i$ and $(d-2)e_k$; if $u\ge0$ with maximum $u_i\ge1$ and minimum $u_k$, compare $(d-2)e_i$ with $e_k$ when $u_k<u_i$, and $(d-2)e_i+e_j$ with $e_i$ when all entries are equal; the case $u\le0$ is symmetric. Thus $P_d$ escapes the two-level and width-two reductions. Nevertheless, every point of the coset $(1-\tfrac{1}{2d},\dots,1-\tfrac{1}{2d})+\Z^d$ in $\R_{\ge0}^d$ satisfies $\sum_{i=1}^d x_i\ge d-\tfrac{1}{2}>d-1$, so $(P_d\cap(z-Q))+\Z^d\subseteq P_d+\Z^d\subsetneq\R^d$ for every partner $Q$ and every target $z\in\R^d$. Since the averaged box produced in the proof of Proposition~\ref{cover} lies in $P\cap(z-Q)$ and meets every coset of $\Z^d$, the hypotheses of Proposition~\ref{cover} can never hold for $P=P_d$. The corresponding four-dimensional example $P_4$ has width two and falls under Proposition~\ref{narrow}(2).

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Ref. & Coords & Starts $(p;q)$ & Basis steps ($|\det|=1$) & Cost & Available slack \\
\midrule
App.~\ref{off} ($[0,1]^4$) & $(x_1,x_2,x_3,x_4)$ & $(0;0)$ & $e_1,e_2,e_3,e_4$ & $(1,1,1,1)$ & $H_i\ge1$ \\
\eqref{ordinary} & $(x,y_i,y_h,y_k)$ & $(0;0)$ & $e,e+f_i,e+f_h,f_k$ & $(3,1,1,1)$ & $H_x\ge5$ \\
\eqref{asym} & $(x,y_i,y_h,y_k)$ & $(e;0)$ & $e,e+f_i,f_h,f_k$ & $(3,1,1,1)$ & $H_x\ge5$ \\
\S\ref{tetra} ($b\ge2$) & $(x,y_i,y_h,y_k)$ & $(e;e)$ & $f_i,f_h,f_k,e$ (or $e+f_i$) & $(3,1,1,1)$ or $(3,2,1,1)$ & $H_x\ge5$ ($H_i\ge2$) \\
\S\ref{triple-one} ($C$) & $(x,y_i,y_j,y_k)$ & $(0;0)$ & $e+f_i,e+f_j,2e+f_i,f_k$ & $(4,2,1,1)$ & $H_x\ge5,H_i\ge3$ \\
\S\ref{triple-one} ($E\ge2$) & $(x,y_j,y_h,y_k)$ & $(0;0)$ & $e,e+f_j,e+f_h,e+f_k$ & $(4,1,1,1)$ & $H_x\ge5$ \\
\eqref{fourbox} & $(x,y_h,y_j,y_k)$ & $(0;0)$ or $(0;f_s)$ & $e,e+f_j,2e+f_h,f_k$ & $(4,1,1,1)$ ($+f_s$) & $H_x\ge5$ ($H_s\ge2$) \\
\eqref{fivebox} & $(x,y_h,y_j,y_k)$ & $(e;0)$ or $(e;f_s)$ & $e,e+f_j,e+f_h,f_k$ & $(4,1,1,1)$ ($+f_s$) & $H_x\ge5$ ($H_s\ge2$) \\
Prop.~\ref{common} (0z) & $(x_1,x_2,y_1,y_2)$ & $(e_{x_1}+e_{y_1};\,\text{same})$ & $e_{x_2}-e_{x_1},e_{y_2}-e_{y_1},e_{x_1},e_{y_1}$ & $(2,1,2,1)$ & $H_{x_1},H_{y_1}\ge2$ \\
Prop.~\ref{common} (1z) & $(x_1,x_2,y_1,r)$ & $(e_{x_1};e_{x_1})$ & $e_{x_2}-e_{x_1},e_{x_1}+e_r,e_r,e_{y_1}$ & $(2,1,1,2)$ & $H_{x_1}\ge2,H_r\ge3$ \\
Prop.~\ref{common} (2z, $c\ge2$) & $(s,u,r,v)$ & $(0;0)$ & $e_u,e_v,e_s+e_r,e_s+2e_r$ & $(2,1,3,1)$ & $H_s,H_r\ge3$ \\
Prop.~\ref{common} (2z, $1,1$) & $(s,u,r,v)$ & $(0;e_s)$ & $e_u,e_v,e_r,e_s+e_r$ & $(2,1,2,1)$ & $H_s,H_r\ge3$ \\
\eqref{shifted} & $(x,t,y_i,y_m)$ & $(e_x;e_x)$ & $e_t-e_x,e_x+f_i,f_i,f_m$ & $(2,1,2,1)$ & $H_x\ge3,H_i\ge2$ \\
\eqref{plain} & $(x,t,y_s,y_m)$ & $(0;0)$ & $e_x,e_x+f_s,f_m,e_t$ & $(2,1,1,1)$ & $H_x\ge3$ \\
\eqref{tetbox} & $(x,t,y_i,y_k)$ & $(f_i;f_i)$ & $e_t,e_x,e_x+f_i,f_k-f_i$ & $(2,1,2,1)$ & $H_x\ge3,H_i\ge2$ \\
\eqref{singlezero} & $(s,u,v,w)$ & $(0;0)$ or $(e_s;0)$ & $e_u,e_s,e_s+f_v,f_w$ & $(2,1,1,1)$ or $(3,1,1,1)$ & $H_s\ge3$ \\
\S\ref{zero} (2sh) & $(s,u,v,w)$ & $(0;0)$ & $e_u,e_s,e_s+f_v,e_s+f_w$ & $(3,1,1,1)$ & $H_s\ge3$ \\
Lem.~\ref{dirred}, \S\ref{zero} ($s\ne l$) & $(x,t,y_s,y_m)$ & $(0;0)$ & $e_x,e_t,f_m,e_x+e_t+f_s$ & $(2,2,1,1)$ & $H_x,H_t\ge3$ \\
\S\ref{zero} (0sh, $l=s$) & $(x,t,y_k,y_m)$ & $(0;0)$ & $e_x,e_x+e_t,e_t+f_k,f_m$ & $(2,2,1,1)$ & $H_x,H_t\ge3$ \\
\S\ref{zero-grow} (2) & $(t,x,y_i,y_k)$ & $(0;0)$ & $e_t+f_i,e_t+f_k,f_i,e_x$ & $(2,1,2,1)$ & $H_t,H_i\ge3$ \\
\S\ref{zero-grow} (3a) & $(t,x,y_i,y_m)$ & $(0;0)$ & $e_x,e_t+f_i,e_t+2f_i,f_m$ & $(2,1,3,1)$ & $H_t,H_i\ge3$ \\
\S\ref{zero-grow} (3b) & $(t,x,y_i,y_m)$ & $(0;e_t)$ & $e_x,e_t+f_i,f_i,f_m$ & $(2,1,2,1)$ & $H_t,H_i\ge3$ \\
App.~\ref{off} ($2\Delta_3$) & $(x,y_s,y_i,y_j)$ & $(0;0)$ & $e_x,e_x+f_s,f_i,f_j$ & $(2,1,1,1)$ & $H_x\ge2$ \\
App.~\ref{off} (prism) & $(w,t,y_1,y_2)$ & $(0;0)$ & $e_w+e_t,e_t,f_1,f_2$ or $e_w,e_t,f_s+e_t,f_j$ & $(1,2,1,1)$ & $H_t\ge2$ \\
\bottomrule
\end{tabular}}
\caption{Summary of local unimodular box placements across Sections~\ref{tetra}--\ref{zero} and Appendix~\ref{off} (rows \eqref{plain} and \eqref{tetbox} are also used with $x$ and $t$ exchanged in Section~\ref{zero}, where $H_t\ge3$). Every basis has determinant $\pm1$ and satisfies \eqref{cost} under the indicated available slack bounds.}
\label{tab:boxes}
\end{table}

\medskip
\appendix
\section{Narrow projections}\label{proj}
We prove Proposition~\ref{narrow}. Boundary targets reduce to Proposition~\ref{low}, so take $z$ interior. Assume neither summand has two vertex levels over any facet, by Lemma~\ref{bundle}.

\subsection{Projection onto a simplex of length two}
For a facet height $x$ of width $2$ whose opposite face has codimension at least $2$, every descending primitive step from a vertex of the opposite face decreases $x$ by $1$ (by the unit gap or smoothness at the bottom endpoint) and releases one of the slacks containing the opposite face, while horizontal steps fix them. Evaluation on this tangent basis shows those slacks sum to $2-x$, giving at least three primitive facet slacks summing to $2$.

Work in arbitrary dimension $d$. Suppose $s+1\ge2$ primitive facet slacks $y_0,\dots,y_s$ sum to $2$ on $P$. Each attains $2$ (else its vertex values lie in $\{0,1\}$, excluded by Lemma~\ref{bundle}). Thus they project $P$ onto $2\Delta_s$, and on $Q$ they sum to a constant $C$ and project onto $C\Delta_s$. Fix integral affine splittings $\sigma_L$ of these projections with the same linear part, adding the constants on $P+Q$. The fibers $P_a,Q_b$ have dimension $f=d-s$ in the kernel lattice $N$ (by simplicity at pure vertices and convexity elsewhere). Note $f=0$ is already excluded by Lemma~\ref{bundle}.

\subsection{A facet identity}
For a non-mass facet $G$ write $g$ for its primitive slack; its restriction to $N$ is primitive whenever $G$ meets a pure fiber. Put $y_I=\sum_{i\in I}y_i$.

\begin{lem}\label{identity}
Let $I\subsetneq\{0,\dots,s\}$ index the pure fibers missed by $G$. If $I=\varnothing$, then $\min g=0$ on every fiber. Otherwise there exist an integer $B_Q$ with $0<B_Q<C$ and a nonempty list $R$ of at most $f$ other non-mass facet slacks such that
\begin{equation}\label{identityeq}
  g+B_L-y_I=\sum_{h\in R} h,\qquad B_P=1,\quad B_{P+Q}=1+B_Q.
\end{equation}
In each polytope $L\in\{P,Q,P+Q\}$ the minimum of $g$ on the fiber over $a$ is $(a_I-B_L)_+$. If $|R|\ge2$, each member of $R$ vanishes somewhere on every pure fiber.
\end{lem}
\begin{proof}
Every vertex of $P$ projects to $2e_i$ or $e_i+e_j$. At a crossing vertex over $e_i+e_j$, keeping the other masses $0$ yields primitive steps in both directions along the projected segment, each moving $1$ unit in projection; at most one releases $g$, so $G$ meets some pure fiber, proving $I$ is proper. If $I=\varnothing$, convexity and matched incidences give $\min g=0$ on every fiber.

Let $J=\{0,\dots,s\}\setminus I\ne\varnothing$. On $G$ we have $y_I\le1$, since a vertex over $e_i+e_{i'}$ ($i,i'\in I$) would have a step in $G$ to a missed pure fiber. For every $i\in I,j\in J$, releasing $y_i$ at a vertex of $G\cap P_{2e_j}$ stays in $G$ and ends at a crossing vertex $w_{ij}\in G$ over $e_i+e_j$.

Evaluate $g+1-y_I$ on the primitive tangent basis at $w_{ij}$. The unique step releasing $g$ increases $y_I$ by $1$ (since an increase is possible in the two-label face and must leave $G$). For every vanishing mass $y_k$ ($k\notin\{i,j\}$), the crossing vertex $w_{kj}$ (if $k\in I$) or $w_{ik}$ (if $k\in J$) lies in the face $G\cap\{y_I=1\}$ with $y_k=1$; because only this step increases $y_k$, it stays in $G\cap\{y_I=1\}$, changing $y_I$ by $0$. The remaining $f$ steps keep all other masses $0$ and change $y_I$ by $0$ or $-1$. Taking the slacks released on the decreasing steps yields \eqref{identityeq} on $P$, with $|R|\le f$ (and $|R|\ge1$, as evaluating at $G\cap P_{2e_j}$ gives $\sum_{h\in R}h=1$). Matching linear parts gives \eqref{identityeq} on $Q$ and $P+Q$.

Every $h\in R$ vanishes at every $w_{ij}$. Releasing $g$ reaches pure $i$ retaining all $h\in R$, while releasing any $h\in R$ reaches pure $j$ retaining all other members of $R$; hence when $|R|\ge2$, each $h\in R$ vanishes on every pure fiber. On $Q$, the matched crossing vertices satisfy $y_I=B_Q\in\Z$, strictly between $0$ and $C$ by the same edges. In each $L$, $g=0$ therefore projects onto $\{y_I\le B_L\}$ and $\{h=0:\forall h\in R\}$ projects onto $\{y_I\ge B_L\}$, proving $\min_{L_a}g=(a_I-B_L)_+$.
\end{proof}

\subsection{Fibers of dimension at most two}
Return to Proposition~\ref{narrow}(1), where $s\ge2$ and $f\le2$. Call a kernel normal direction \emph{common} if it is supplied by a facet meeting all pure fibers ($I=\varnothing$) or by a pair $g,h$ in \eqref{identityeq} with $R=\{h\}$ (taking negative slack gradients as outer normals).

Every common direction is a facet normal of every fiber on both sides: for $I=\varnothing$, at any vertex of $G\cap P_{2e_k}$, $g$ and the $s$ vanishing masses leave $d-s-1=f-1$ independent edges in $G\cap P_{2e_k}$, so interpolation produces an $(f-1)$-face in every fiber; for $R=\{h\}$, the tangent calculation at $w_{ij}$ gives $f-1$ independent steps fixing $g,h$ and all masses, and interpolating on $\{y_I\le B_L\}$ and $\{y_I\ge B_L\}$ gives $(f-1)$-faces everywhere.

For $f=2$, any noncommon facet $G$ has $I\ne\varnothing$ and $|R|=2$, say $R=\{h_1,h_2\}$. By Lemma~\ref{identity}, both $h_1,h_2$ vanish on every pure fiber, so both are common normals of the first kind. At the pure $i$-vertex reached by releasing $g$, $\sigma_G=\operatorname{cone}(n_{h_1},n_{h_2})$ is a smooth (strictly convex) two-cone containing no common ray in its interior, with $n_g=n_{h_1}+n_{h_2}$. Two such strictly convex cones with boundary rays in the common set and interiors disjoint from it either coincide or have disjoint interiors. Hence inside any pure fan, the neighbors of each extra ray $n_g$ are precisely $n_{h_1},n_{h_2}$; deleting all extra rays merges disjoint pairs of subcones back into $\sigma_G$, yielding a smooth complete common fan $\Sigma_0$. Every fiber fan is obtained from $\Sigma_0$ by optional insertions of the sum in each two-cone (specifically, an extra ray $n_g$ with $|R|=2$ appears as an edge of the fiber $L_a$ precisely when $a_I<B_L$, shrinking to a vertex at $a_I=B_L$; for a common pair $R=\{h\}$ at $a_I=B_L$, the crossing edges supply the positive-length edge on $g=h=0$), and integral minima ($B_Q\in\Z$) plus smooth cones make all integral-mass fibers lattice polytopes.

\st{Any integral split works} Write $Z\in\Z_{\ge0}^{s+1}$ (sum $2+C$) for the target masses and choose any integral split $Z=a+b$ with sums $2$ and $C$. On $K=P_a+Q_b$, each facet normal $n$ comes from one summand (since $f\le2$) and is realized by a non-mass facet $G$. By \eqref{identityeq}, the minimum increase on $K$ relative to $(P+Q)_Z$ is $0$ or
\[
  (a_I-1)_+ + (b_I-B_Q)_+ - (Z_I-1-B_Q)_+ \le 1,
\]
as $a_I\in\{0,1,2\}$. Because $z$ is interior, $g_{P+Q}(z)\ge1$ and (when $I\ne\varnothing$) $\sum_{h\in R}h_{P+Q}(z)\ge|R|\ge1$, so \eqref{identityeq} gives $g_{P+Q}(z)\ge(Z_I-1-B_Q)_++1$. Thus the fiber projection of $z$ lies in $K$. Interval addition ($f=1$) or Lemma~\ref{planar} ($f=2$) produces the lattice decomposition.

\subsection{A planar addition lemma}
\begin{lem}\label{planar}
Let $U,V$ be lattice polygons whose normal fans are obtained from a common smooth complete fan $\Sigma_0$ by optionally inserting the sum of the two primitive boundary generators in each two-cone. Then $(U+V)_N=U_N+V_N$.
\end{lem}
\begin{proof}
If $|\Sigma_0|=3$, smoothness forces the primitive rays of $\Sigma_0$ to be $n_1,n_2,-(n_1+n_2)$, so all allowed rays of $U$ and $V$ lie in $\{\pm n_1,\pm n_2,\pm(n_1+n_2)\}$. Hence $U\cap(z-V)$ is cut out by integral interval bounds $L_1\le a\le U_1$, $L_2\le b\le U_2$, and $L_3\le a+b\le U_3$. Real feasibility gives $L_1\le U_1$, $L_2\le U_2$, $L_3\le U_3$, $L_3\le U_1+U_2$, and $L_1+L_2\le U_3$, so $a=\max(L_1,L_3-U_2)$ and $b=\max(L_2,L_3-a)$ directly yield an integer point in $U\cap(z-V)$.

Assume now $|\Sigma_0|\ge4$. Boundary targets split on exposed edges by interval addition, so take $z$ interior. Neither $U$ nor $V$ is a triangle, so by Lemma~\ref{smallcorner} ($k=2$) every smooth corner of $U$ or $V$ contains its unit coordinate square.

We use the separation argument of Proposition~\ref{cover} on the common refinement of the two fans: at each refined cone with matched vertices $p\in U,q\in V$, it suffices to place a common unit lattice-basis parallelogram $A$ (based at $0$) in $U-p$ and $V-q$ whose opposite corner $b$ satisfies $n(p+q+b)\ge n(z)$ for both cone generators $n$.

On a cone unchanged in both fans, or on either refined cone when both fans insert the same ray, the unit square in the common chart fits on both sides. By symmetry, it remains to consider a cone where only $U$ inserts a ray: take the two original facet slacks $(a,b)$ as coordinates on each side. Then $V$ has corner $(0,0)$, while $U$ has a cut $a+b\ge D$ ($D\ge1$) with vertices $(D,0),(0,D)$. Since the original rays remain facets of $U$, the next lattice steps along them give $(D+1,0),(0,D+1)\in U$. If $a(z)+b(z)=D+1$, then $z$ lies on $[(D+1,0),(0,D+1)]\subset U$ (as $a(z),b(z)\ge1$), so pairing with $(0,0)\in V$ decomposes $z$.

Otherwise $a(z)+b(z)\ge D+2$, so the common coordinate square at $(D,0)$ on $U$ and $(0,0)$ on $V$ (and symmetrically at $(0,D)$) has acceptable cost $D+2$ in $a+b$ (slack cost $2$ on the inserted ray). Write $u=a+b-D,v=b$ at $(D,0)$. Here $(1,1)=(D,1)$ lies on $[(D+1,0),(0,D+1)]\subset U$; only $(2,1)$ needs checking. If the $u$-axis has length $A\ge1$, failure of $(2,1)$ forces the upper $u$-endpoint at $v=1$ to equal $1$, giving supporting line $u+(A-1)v\le A$. Testing $(0,D+1)\in U$ (where $u=1,v=D+1\ge2$) forces $A=1$. Hence $U$ is the four-ray trapezoid $D\le a+b\le D+1$, $a,b\ge0$. Since the cut is an inserted ray outside $\Sigma_0$, the fan of $U$ has at least $|\Sigma_0|+1\ge5$ rays, contradicting that the trapezoid has at most four facets.
\end{proof}

\subsection{Parallel end facets and a simplex in the middle}
We isolate the structure of the middle section of a width-$2$ slab (also used in Appendix~\ref{off}).

\begin{lem}[Middle section between parallel end facets]\label{middlecone}
Let $P$ be a smooth lattice polytope with parallel opposite facets at heights $u=0$ and $u=2$. Then the middle section $P_1=P\cap\{u=1\}$ is a lattice polytope, and every primitive extreme step at a vertex of $P_1$ increases each vanishing ambient facet slack by at most $1$.
\end{lem}
\begin{proof}
Every nonhorizontal primitive edge step changes $u$ by $\pm1$ (either by the unit gap or by smoothness at an end facet), so every edge crossing $u=1$ meets $u=1$ at a lattice point; hence $P_1$ is a lattice polytope. At a direct edge crossing, eliminating the edge coordinate yields a smooth cone in $P_1$ whose primitive steps increase each vanishing ambient slack by $0$ or $1$. At an ambient vertex $v\in P_1$, let $d_1,\dots,d_r$, $a_1,\dots,a_t$, and $g_1,\dots,g_m$ be its descending, ascending, and horizontal primitive steps ($r,t\ge1$, else $u$ would be minimized or maximized at $1$). Matching coefficients of equal total in the two sign lists shows that the primitive extreme steps of $P_1$ at $v$ are precisely $d_i+a_j$ and $g_k$, each increasing every vanishing ambient slack by $0$ or $1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{narrow}(2)]
Write $L_h=L\cap\{u=h\}$, where $P$ has height $2$ and $Q$ has height $C$. The argument works in any dimension.

\st{Exact splitting along edges} For $1\le H\le C+1$, we have $(P+Q)_H=P_1+Q_{H-1}$. Indeed, every vertex of $(P+Q)_H$ is an ambient vertex (matching height $1$ on $P$, since $0,2$ match $0,C$) or lies on a rising edge whose height intervals on $P,Q$ are $[0,1],[0,B]$ or $[1,2],[B,C]$ or $[0,2],[0,C]$ ($0<B<C$). In every case, because the sum of intervals contains $H$, they contain $1$ and $H-1$ respectively, and parallelism adds the two edge points. Take convex hulls.

\st{A simplex middle section} Suppose $P_1$ is a simplex of dimension $n$. At each ambient middle vertex with $r$ descending, $t$ ascending, and $m$ horizontal steps, Lemma~\ref{middlecone} gives $rt+m$ extreme rays in dimension $r+t+m-1$, so simplicity forces $\min(r,t)=1$, making those rays a lattice basis. Hence $P_1$ is a smooth $n$-simplex with primitive barycentric masses $y_0,\dots,y_n$ of sum $A$. Every non-end facet meets $P_1$, and its slack restricts on $P_1$ either to a single mass $y_i$ or to a sum $\sum_{i\in I}y_i$ ($|I|\ge2$): at a direct crossing the tight slacks are coordinates, and at an ambient middle vertex the lone coefficient of one sign equals the sum of the opposite coefficients. Every simplex facet direction occurs.

For each extra facet with $|I|\ge2$, its zero face on $P_1$ has vertex set $J=\{0,\dots,n\}\setminus I\ne\varnothing$ (since the facet meets $P_1$). Distinct extra facets have pairwise disjoint sets $J$: at any common vertex of $P_1$, $n$ incident ambient facets already supply its $n$ simplex slacks, leaving room for at most one extra ambient facet.

Write $H_r$ for the slack of a non-end facet $r$ on $P+Q$ evaluated at $z$, and $I_r\subseteq\{0,\dots,n\}$ for its mass support on $P_1$. For each $i$, set $M_i=\min\bigl(A,\min_{I_r=\{i\}} H_r\bigr)\in\Z_{\ge0}$ (taking $M_i=A$ if no non-end facet has $I_r=\{i\}$), so any $x_P\in P_1$ with $z-x_P\in Q_{H-1}$ satisfies $0\le y_i\le M_i$ and $\sum_{i=0}^n y_i=A$. Setting $w_i=M_i-y_i$, the constraints on $w$ are $0\le w_i\le M_i$, fixed integer sum $\sum_{i=0}^n w_i=B':=\sum_{i=0}^n M_i-A$, and for each extra facet $r$ ($|I_r|\ge2$) an integral upper cap $\sum_{j\in J_r}w_j\le U_{J_r}:=\sum_{j\in J_r}M_j-A+H_r$ on pairwise disjoint blocks $J_r$ (assigning cap $B'$ to unused singletons). Since $(P+Q)_H=P_1+Q_{H-1}$, real feasibility of $w$ guarantees $U_J\ge0$ and $\sum_J\min\bigl(U_J,\sum_{j\in J}M_j\bigr)\ge B'$. Greedily filling blocks to integer totals up to $\min\bigl(U_J,\sum_{j\in J}M_j\bigr)$ summing to $B'$, and then greedily filling each entry $w_i\in[0,M_i]$ integrally, yields an integer point $x_P\in P_1\cap M$ with $z-x_P\in Q_{H-1}\cap M$.
\end{proof}

\section{Vertices off the marked triangles}\label{off}
We prove Proposition~\ref{unmarked}. At a matched vertex $v$ incident to no marked triangle, try the ordinary unit cube $[0,1]^4$ on both sides. If it fails on a side $P$, choose a smallest coordinate face of $P$ at $v$ missing its opposite cube corner $\one$; all proper corners in that face occur. A two-dimensional failure would mark $v$ by Lemma~\ref{smallcorner}.

\subsection{A missing corner on a three-face}
In a failing three-face $F_3$ of $P$, if all three incident facet slacks at $v$ reach $2$ in $F_3$, Lemma~\ref{smallcorner} gives $F_3=2\Delta_3$. Otherwise an incident two-face $E$ at $v$ has width $1$ in $F_3$. Applying Lemma~\ref{bundle} to $E\subset F_3$: if the opposite face has codimension $s\ge2$ in $F_3$, then $v$ has two unit connecting edges spanning a unit triangle at $v$, impossible; if $s=1$, the fiber polygons have matched primitive steps and the missing corner of $F_3$ is a missing square on the opposite two-face $E_{\mathrm{top}}$, making $E_{\mathrm{top}}$ a unit triangle by Lemma~\ref{smallcorner}. Thus only two configurations arise:

\st{A tetrahedral facet of length two} Let $x=0$ be this facet; its partner also has length $\ge2$ since $v$ is unmarked. Write the mass sum on $P$ as $2+bx$. If $b\le-2$, width is $1$ (excluded by Lemma~\ref{bundle}); if $b=-1$, then $x+\sum_{r=0}^3 y_r=2$ (excluded by Proposition~\ref{narrow}(1)); if $b=0$, Proposition~\ref{narrow}(1) again applies. For $b\ge1$, $H_x=1$ splits via the first layer and partner base. For $H_x\ge2$, use $e_x,e_x+f_s,f_i,f_j$ from $0$ (cost $(2,1,1,1)$) with $s$ chosen by Lemma~\ref{onestep} at $m=1$: heights $0,1$ hold the unsheared corners, and height $2$ has mass total $\ge4$, supplying both $s$ and the starting label.

\st{A triangular prism} Let $t=0$ be the prism facet and $x=0$ its marked end inside $t=0$. Write
\[
  w=A_L+pt-x,\qquad \sum_{i=0}^2 y_i=a_L+bx+ct,
\]
where $w$ vanishes on the far end. On $P$, $A_P=a_P=1$, and $p,b\ge1$ (else $x$ has width $1$ or the far end is also marked). The first step at $x=0$ gives $c\ge-1$. Lifting both end triangles from $t=0$ to $t=1$ and taking convex hulls gives full mass triangles throughout $0\le x\le A_L+pt$ for $t\in\{0,1\}$ (allowing a degenerate lifted triangle). Hence $H_t=1$ splits via $t\in\{0,1\}$, then $x$, then masses.

Thus $H_t\ge2$. Put $\delta=bp+c$. If $bp=1,c=-1$, then $w+\sum y_i=2$ on $P$, excluded by Proposition~\ref{narrow}(1). Otherwise $\delta\ge1$, and for $0\le w\le1$ the mass total satisfies
\[
  a_L+b(A_L-w)+\delta t\ge 1+t.
\]
Work at the far vertex of label $0$ in coordinates $(w,t,y_1,y_2)$. Each pure polygon $D_j$ in $(x,t)$ contains $[0,A_L+p]\times\{1\}$; call $D_j$ \emph{capped} if $\max_{D_j}t=1$. A far stop at $w=0,t=1$ has additional facet
\[
  t\le 1+\alpha^j w+\sum_{i\ne j}\beta_i^j y_i,
\]
with $\alpha^j,\beta_i^j\in\Z_{\ge0}$. A cap is precisely a stop with $\alpha^j=0$; ambient width $\ge2$ guarantees some $\beta_i^j>0$.

For an uncapped $D_j$, Lemma~\ref{turn} at both endpoints gives $[1,A_L+2p-1]\times\{2\}\subseteq D_j$, so $(w,t)=(1,2)$ occurs. At a far stop with $\beta_i^j>0$, releasing $y_i$ by $1/\beta_i^j$ gives the transfer at $(w,t)=(0,2)$. For a cap, the cap facet is distinct from $y_j=0$ (as $b\ge1$), so $y_j>0$ at $(x,t)=(0,1)$ on $D_j$ (else five distinct facets would meet there, contradicting simplicity). Releasing $y_i$ at $(x,t)=(0,1)$ keeping $x=0$ reaches $t=2$ with $y_i=1/\beta_i^j$ and the third label zero; interpolating between $w=0$ and $w=A_L+2p$ yields the transfer at $(w,t)=(1,2)$.

\st{Choosing the shear}
\begin{itemize}
\item If label $0$ is uncapped on both sides, every capped label $j$ has $\beta_0^j>0$ (else its cap facet would cap $D_0$) and can use label $0$ as receiver. Replace $e_w$ by $e_w+e_t$ (cost $2$ in $t$, $1$ elsewhere): at $t=2$ only $w=1$ occurs, with $y_0\ge1$, so Lemma~\ref{pay} applies.
\item Otherwise pick a positive receiver $s$ in the cap facet $F_0$ of label $0$ on a witnessing side. On either side, any far stop of $j$ with $\beta_0^j=0$ restricts on the pure far edge of $0$ to $t\le1$, forcing that edge to end at $t=1$ and hence $F_j=F_0$ by simplicity; moreover $j\ne s$ since $y_s>0$ and $\beta_s^0\ge1$ at the far stop of $s$. Thus $j$ can use $s$. Replace $f_s$ by $f_s+e_t$ (cost $2$ in $t$, $1$ elsewhere): at $t=2$ both $y_0,y_s\ge1$ by the mass bound, settling both $w=0$ and $w=1$.
\end{itemize}
For either shear, $t=1$ lies in the full strip; at $t=0,w=0$ the mass total is $a_L+bA_L\ge2$, and at $t=0,w=1$ at most one mass step is used. Both shears are unimodular.

\subsection{A missing corner in the middle}
Suppose all proper corners of $[0,1]^4$ occur on the failing side $P$, while $\one\notin P$. If all four incident widths on $P$ are at least $3$, Lemma~\ref{smallcorner} gives $P=3\Delta_4$, already settled by Lemma~\ref{bundle}. Otherwise an incident height $x$ on $P$ has width $2$, with parallel opposite facets by Proposition~\ref{narrow}(1). In the middle section $R=P\cap\{x=1\}$, take the remaining three incident slacks as coordinates; all proper corners of $[0,1]^3$ belong to $R$ and $\one\notin R$.

Each of these three slacks reaches $2$ on $R$: its maximum on $P$ is at least $2$, and if attained on an end facet, averaging that point with a vertex of the opposite end where the slack is at least $1$ (such a vertex exists since the end is a different facet) yields a value $\ge3/2$ on $R$, hence $\ge2$ because $R$ is a lattice polytope by Lemma~\ref{middlecone}. By Lemma~\ref{middlecone}, $R$ satisfies the step hypothesis of Lemma~\ref{smallcorner}, forcing $R=2\Delta_3$, contrary to Proposition~\ref{narrow}(2). This proves Proposition~\ref{unmarked}.

\st{Acknowledgments} The author thanks Francisco Santos for his suggestions on extending the common-fan covering argument from dimension three to dimension four.

\st{Declaration of AI Assistance} The author used GPT-6.3 Astra to explore mathematical ideas, develop proofs and polish the manuscript. GPT-6.3 Astra, Gemini 4 Neon and Claude Opus 5.5 assisted with the Lean formalization and its verification. GPT-6.2 Sol also assisted with proof auditing and simplification. The author directed the research and verification. The author has reviewed and understands the main proof strategy and substantial portions of the arguments; some case analyses have not yet been individually checked by the author. The author takes full responsibility for the contents.

\end{document}